\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{amssymb,microtype,booktabs,array,xcolor,graphicx}
\usepackage{hyperref}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{colorlinks=true,citecolor=citeblue,linkcolor=refred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdfdisplaydoctitle=true,
 pdftitle={Thirty-six series of Sun for 1/pi and the transfer of periods along modular correspondences},
 pdfauthor={Vedran Mendusic and Santiago Pineda Montoya}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathbb H}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}

\newcommand{\Fh}[1]{F_{#1}}
\newcommand{\mean}[1]{\langle #1\rangle}
\newcommand{\cW}{\mathcal W}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fq}{\mathfrak q}
\newcommand{\sU}{\mathsf U}
\newcommand{\sff}{\mathsf f}
\newcommand{\su}{\mathsf u}
\newcommand{\sv}{\mathsf v}
\newcommand{\LL}{\mathrm L}
\newcommand{\Ls}{\mathrm L^{\!*}}
\newcommand{\Ctwo}{\mathrm C_2}
\newcommand{\Qthree}{\mathrm Q_3}
\newcommand{\Cthree}{\mathrm C_3}
\newcommand{\Qfour}{\mathrm Q_4}
\newcommand{\Cfour}{\mathrm C_4}
\newcommand{\conj}[1]{\overline{#1}}
\allowdisplaybreaks[1]
\title[Period transfer and thirty-six series for $1/\pi$]{Thirty-six series of Sun for $1/\pi$ and the transfer of periods along modular correspondences}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address[V.~Men\dj{}u\v{s}i\'c]{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address[S.~Pineda Montoya]{Independent researcher, Medell\'in, Colombia}
\email[S.~Pineda Montoya]{sapinedamoscience@gmail.com}
\date{25 December 2026}
\begin{document}
\begin{abstract}
Z.-W.~Sun conjectured thirty-six series for $1/\pi$ whose summands are the product of a pair of binomial coefficients of one of the types $\binom{2n}n^2$, $\binom{2n}n\binom{3n}n$, $\binom{4n}{2n}\binom{2n}n$, a generalized central trinomial coefficient $T_n(b,c)$, a geometric factor and a weight that is linear in $n$, or linear times $n/(n+1)$, or quadratic divided by $(2n-1)^2$. All thirty-six are proved. By a formula of Brafman each sum is a linear form, with coefficients in a quadratic or biquadratic number field, in the three numbers $F(x)F(y)$, $F'(x)F(y)$ and $F(x)F'(y)$, where $F={}_2F_1(s,1-s;1;\cdot)$ with $s\in\{\frac12,\frac13,\frac14\}$ and the arguments $x$, $y$ are joined by modular correspondences. A correspondence that starts at $x$ is recorded by three algebraic numbers, and four rules, which rest on the Wronskian of the Gauss equation, convert these records into the value of the series. Correspondences of degree two and three are given by rational parametrisations, among them a cubic transformation of ${}_2F_1(\frac14,\frac34;1;\cdot)$ with a rational parameter; those of degree $5$, $7$, $13$ and $17$ are given by modular equations on $X_0(2)$ and $X_0(3)$. Twenty-three of the thirty-six series are obtained from two correspondences without any earlier evaluation. The other thirteen follow from series of Chan, Wan and Zudilin along one correspondence; at five of the points concerned the arguments are not real, and the choice of the branches is justified. The same computation proves the eight series (III6)--(III13) of Sun's earlier list, yields six further series with shifted weights, and reproduces fourteen series of Chan, Wan and Zudilin and their two companion series. Every verification is an identity in a multiquadratic number field and is carried out exactly by a program in the code archive of the paper.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and main results}\label{s:intro}
In Section~3 of \cite{Sun20}, Z.-W.~Sun stated three conjectures, numbered 3.1, 3.2 and 3.3, which contain thirty-six series for $1/\pi$. The summand of each series is the product of a pair of binomial coefficients of one of three types, a generalized central trinomial coefficient, a power of a rational number and a weight; the weight is a linear polynomial in the summation index $n$, or a linear polynomial multiplied by $n/(n+1)$, or a quadratic polynomial divided by $(2n-1)^2$. Twenty-three of the thirty-six series accompany series with a linear weight that Sun had conjectured about ten years earlier \cite{Sun14,SunList} and that were proved by Chan, Wan and Zudilin \cite{CWZ13}; the remaining thirteen are attached to new parameters or to series of the earlier list that are not among those of \cite{CWZ13}. All thirty-six series are proved below, by one mechanism that treats the three kinds of weights alike, and the same mechanism settles eight further series of the earlier list. The mechanism is elementary once it is set up: a series becomes a linear form in three products of values of a hypergeometric function and its derivative, and each algebraic correspondence between the two arguments removes one of the three unknown products.

For complex numbers $b$ and $c$ the generalized central trinomial coefficient is the coefficient of $z^n$ in $(z^2+bz+c)^n$,
\begin{equation}\label{eq:T}
T_n(b,c)=[z^n](z^2+bz+c)^n=\sum_{i=0}^{\lfloor n/2\rfloor}\binom n{2i}\binom{2i}{i}\,b^{n-2i}c^{i}.
\end{equation}
The three types of series are distinguished by the factor
\begin{equation}\label{eq:K}
K^{\mathrm I}_n=\binom{2n}n^{2},\qquad K^{\mathrm{II}}_n=\binom{2n}n\binom{3n}n,\qquad K^{\mathrm{III}}_n=\binom{4n}{2n}\binom{2n}n ,
\end{equation}
and a series of type $J\in\{\mathrm I,\mathrm{II},\mathrm{III}\}$ with weight $\omega$ and parameters $(b,c,m)$ is
\begin{equation}\label{eq:shape}
\sum_{n=0}^{\infty}\omega(n)\,K^{J}_n\,\frac{T_n(b,c)}{m^n}.
\end{equation}
Since $\binom{2n}{n+1}=\frac{n}{n+1}\binom{2n}{n}$, a weight $(dn+e)\,n/(n+1)$ amounts to the linear weight $dn+e$ together with the replacement of one factor $\binom{2n}n$ by $\binom{2n}{n+1}$; this is how the series are written in \cite{Sun20}, where the summation index is called~$k$.

\subsection{The four theorems}\label{ss:results}
The first three theorems are Conjectures 3.1, 3.2 and 3.3 of \cite{Sun20}, and the fourth concerns the last eight series of Conjecture~III of \cite{SunList}. The labels in the tables are those of \cite{Sun20} and \cite{SunList}.

\begin{mainthm}[Type I]\label{t:A}
For each of the eleven rows of Table~\textup{\ref{tab:I}} the series \eqref{eq:shape} of type~$\mathrm I$ converges absolutely and
\begin{equation}\label{eq:thmA}
\sum_{n=0}^{\infty}\omega(n)\binom{2n}n^{2}\frac{T_n(b,c)}{m^n}=\frac{C}{\pi}.
\end{equation}
For example,
\begin{align}
\sum_{n=0}^{\infty}\frac{50n+1}{(-256)^n}\binom{2n}{n}\binom{2n}{n+1}T_n(1,16)&=\frac{8}{3\pi},\label{eq:I1p}\\
\sum_{n=0}^{\infty}\frac{100n^2-4n-7}{(2n-1)^2\,(-256)^n}\binom{2n}{n}^{2}T_n(1,16)&=-\frac{24}{\pi},\label{eq:I1pp}\\
\sum_{n=0}^{\infty}\frac{6n+1}{256^n}\binom{2n}{n}^{2}T_n(8,-2)&=\frac{2\sqrt{8+6\sqrt2}}{\pi}.\label{eq:I5}
\end{align}
\end{mainthm}

\begin{mainthm}[Type II]\label{t:B}
For each of the fourteen rows of Table~\textup{\ref{tab:II}} the series \eqref{eq:shape} of type~$\mathrm{II}$ converges absolutely and
\begin{equation}\label{eq:thmB}
\sum_{n=0}^{\infty}\omega(n)\binom{2n}n\binom{3n}n\frac{T_n(b,c)}{m^n}=\frac{C}{\pi}.
\end{equation}
For example,
\begin{equation}\label{eq:II13}
\begin{aligned}
\sum_{n=0}^{\infty}\frac{9n+2}{(-675)^n}\binom{2n}{n}\binom{3n}{n}T_n(15,-5)&=\frac{7\sqrt{15}}{8\pi},\\
\sum_{n=0}^{\infty}\frac{45n+31}{(-675)^n}\binom{2n}{n+1}\binom{3n}{n}T_n(15,-5)&=-\frac{19\sqrt{15}}{8\pi}.
\end{aligned}
\end{equation}
\end{mainthm}

\begin{table}[!htb]
\centering
\caption{The series of type~I: Conjecture~3.1 of \cite{Sun20}. The sum of the series \eqref{eq:shape} is $C/\pi$.}\label{tab:I}
\smallskip
\footnotesize\setlength{\tabcolsep}{7pt}\renewcommand{\arraystretch}{1.42}
\begin{tabular}{@{}lcccc@{}}
\toprule
label&$\omega(n)$&$(b,c)$&$m$&$C$\\
\midrule
(I1$'$)&$\frac{(50n+1)\,n}{n+1}$&$(1,16)$&$-256$&$\frac{8}{3}$\\
(I1$''$)&$\frac{100n^2-4n-7}{(2n-1)^2}$&$(1,16)$&$-256$&$-24$\\
(I2$'$)&$\frac{(30n+23)\,n}{n+1}$&$(34,1)$&$-1024$&$-\frac{20}{3}$\\
(I2$''$)&$\frac{36n^2-12n+1}{(2n-1)^2}$&$(34,1)$&$-1024$&$-6$\\
(I3$'$)&$\frac{(110n+103)\,n}{n+1}$&$(194,1)$&$4096$&$304$\\
(I3$''$)&$\frac{20n^2+28n-11}{(2n-1)^2}$&$(194,1)$&$4096$&$-6$\\
(I4$'$)&$\frac{(238n+263)\,n}{n+1}$&$(62,1)$&$4096$&$\frac{112\sqrt{3}}{3}$\\
(I4$''$)&$\frac{44n^2+4n-5}{(2n-1)^2}$&$(62,1)$&$4096$&$-4\sqrt{3}$\\
(I5)&$6n+1$&$(8,-2)$&$256$&$2\sqrt{8+6\sqrt2}$\\
(I5$'$)&$\frac{(2n+3)\,n}{n+1}$&$(8,-2)$&$256$&$\frac{6\sqrt{8+6\sqrt2}-16\sqrt[4]{2}}{3}$\\
(I5$''$)&$\frac{4n^2+2n-1}{(2n-1)^2}$&$(8,-2)$&$256$&$-\frac{3\sqrt[4]{2}}{4}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[!htb]
\centering
\caption{The series of type~II: Conjecture~3.2 of \cite{Sun20}.}\label{tab:II}
\smallskip
\footnotesize\setlength{\tabcolsep}{7pt}\renewcommand{\arraystretch}{1.42}
\begin{tabular}{@{}lcccc@{}}
\toprule
label&$\omega(n)$&$(b,c)$&$m$&$C$\\
\midrule
(II1$'$)&$\frac{(3n+4)\,n}{n+1}$&$(18,6)$&$972$&$\frac{63\sqrt{3}}{40}$\\
(II2$'$)&$\frac{(91n+107)\,n}{n+1}$&$(10,1)$&$10^3$&$\frac{275\sqrt{3}}{18}$\\
(II3$'$)&$\frac{(195n+83)\,n}{n+1}$&$(198,1)$&$18^3$&$\frac{9423\sqrt{3}}{10}$\\
(II4$'$)&$\frac{(483n-419)\,n}{n+1}$&$(970,1)$&$30^3$&$6550\sqrt{3}$\\
(II5$'$)&$\frac{(666n+757)\,n}{n+1}$&$(730,729)$&$30^3$&$\frac{3475\sqrt{3}}{4}$\\
(II6$'$)&$\frac{(8427573n+8442107)\,n}{n+1}$&$(102,1)$&$102^3$&$\frac{125137\sqrt{6}}{20}$\\
(II7$'$)&$\frac{(959982231n+960422503)\,n}{n+1}$&$(198,1)$&$198^3$&$\frac{5335011\sqrt{3}}{20}$\\
(II10$'$)&$\frac{(99n+1)\,n}{n+1}$&$(26,729)$&$24^3$&$\frac{16\,(289\sqrt{15}-645\sqrt3)}{15}$\\
(II11$'$)&$\frac{(45n+1)\,n}{n+1}$&$(70,3645)$&$-5400$&$\frac{345\sqrt3-157\sqrt{15}}{6}$\\
(II12$'$)&$\frac{(252n-1)\,n}{n+1}$&$(40,1458)$&$-13500$&$\frac{25\,(1212\sqrt3-859\sqrt6)}{24}$\\
(II13)&$9n+2$&$(15,-5)$&$-675$&$\frac{7\sqrt{15}}{8}$\\
(II13$'$)&$\frac{(45n+31)\,n}{n+1}$&$(15,-5)$&$-675$&$-\frac{19\sqrt{15}}{8}$\\
(II14)&$39n+7$&$(18,-3)$&$-1944$&$9\sqrt{3}$\\
(II14$'$)&$\frac{(312n+263)\,n}{n+1}$&$(18,-3)$&$-1944$&$-\frac{45\sqrt{3}}{2}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{mainthm}[Type III]\label{t:C}
For each of the eleven rows of Table~\textup{\ref{tab:III}} the series \eqref{eq:shape} of type~$\mathrm{III}$ converges absolutely and
\begin{equation}\label{eq:thmC}
\sum_{n=0}^{\infty}\omega(n)\binom{4n}{2n}\binom{2n}n\frac{T_n(b,c)}{m^n}=\frac{C}{\pi}.
\end{equation}
For example,
\begin{equation}\label{eq:III12p}
\sum_{n=0}^{\infty}\frac{39600310408\,n+39624469807}{39216^{2n}}\binom{4n}{2n}\binom{2n}{n+1}T_n(39202,1)=\frac{1334161\sqrt{817}}{\pi}.
\end{equation}
\end{mainthm}

The points $(b,c,m)$ of the series (III6$'$)--(III10$'$) and (III12$'$) carry the series (III6)--(III10) and (III12) of \cite{SunList}, which have a linear weight. These, and two further series of the same list that sit at closely related points, are obtained together with the primed series.

\begin{mainthm}[The series (III6)--(III13)]\label{t:D}
For each of the eight rows of Table~\textup{\ref{tab:D}},
\begin{equation}\label{eq:thmD}
\sum_{n=0}^{\infty}(dn+e)\binom{4n}{2n}\binom{2n}n\frac{T_n(b,1)}{m^n}=\frac{C}{\pi}.
\end{equation}
For example,
\begin{equation}\label{eq:III13}
\sum_{n=0}^{\infty}\frac{3080\,n-58871}{39216^{2n}}\binom{4n}{2n}\binom{2n}{n}T_n(23990402,1)=\frac{17974\sqrt{2451}}{\pi}.
\end{equation}
\end{mainthm}

\begin{table}[!htb]
\centering
\caption{The series of type~III: Conjecture~3.3 of \cite{Sun20}.}\label{tab:III}
\smallskip
\footnotesize\setlength{\tabcolsep}{7pt}\renewcommand{\arraystretch}{1.42}
\begin{tabular}{@{}lcccc@{}}
\toprule
label&$\omega(n)$&$(b,c)$&$m$&$C$\\
\midrule
(III1$'$)&$\frac{(17n+18)\,n}{n+1}$&$(52,1)$&$66^2$&$\frac{77\sqrt{33}}{12}$\\
(III2$'$)&$\frac{(4n+3)\,n}{n+1}$&$(110,1)$&$-96^2$&$-\frac{\sqrt{6}}{3}$\\
(III3$'$)&$\frac{(8n+9)\,n}{n+1}$&$(98,1)$&$112^2$&$\frac{154\sqrt{21}}{135}$\\
(III4$'$)&$\frac{(3568n+4027)\,n}{n+1}$&$(257,256)$&$264^2$&$\frac{869\sqrt{66}}{10}$\\
(III5$'$)&$\frac{(144n+1)\,n}{n+1}$&$(7,4096)$&$-168^2$&$\frac{7\,(1745\sqrt{42}-778\sqrt{210})}{120}$\\
(III6$'$)&$\frac{(3496n+3709)\,n}{n+1}$&$(322,1)$&$336^2$&$182\sqrt{7}$\\
(III7$'$)&$\frac{(286n+229)\,n}{n+1}$&$(1442,1)$&$336^2$&$\frac{1113\sqrt{210}}{20}$\\
(III8$'$)&$\frac{(8426n+8633)\,n}{n+1}$&$(898,1)$&$912^2$&$\frac{703\sqrt{114}}{20}$\\
(III9$'$)&$\frac{(1608n+79)\,n}{n+1}$&$(12098,1)$&$912^2$&$\frac{67849\sqrt{399}}{105}$\\
(III10$'$)&$\frac{(134328722n+134635283)\,n}{n+1}$&$(10402,1)$&$10416^2$&$\frac{93961\sqrt{434}}{4}$\\
(III12$'$)&$\frac{(39600310408n+39624469807)\,n}{n+1}$&$(39202,1)$&$39216^2$&$1334161\sqrt{817}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[!htb]
\centering
\caption{The series (III6)--(III13) of Conjecture~III of \cite{SunList}; here $c=1$.}\label{tab:D}
\smallskip
\footnotesize\setlength{\tabcolsep}{9pt}\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lcccc@{}}
\toprule
label&$dn+e$&$b$&$m$&$C$\\
\midrule
(III6)&$760n+71$&$322$&$336^2$&$126\sqrt{7}$\\
(III7)&$10n-1$&$1442$&$336^2$&$\frac{7\sqrt{210}}{4}$\\
(III8)&$770n+69$&$898$&$912^2$&$\frac{95\sqrt{114}}{4}$\\
(III9)&$280n-139$&$12098$&$912^2$&$95\sqrt{399}$\\
(III10)&$84370n+6011$&$10402$&$10416^2$&$\frac{3689\sqrt{434}}{4}$\\
(III11)&$8840n-50087$&$1684802$&$10416^2$&$7378\sqrt{8463}$\\
(III12)&$11657240n+732103$&$39202$&$39216^2$&$80883\sqrt{817}$\\
(III13)&$3080n-58871$&$23990402$&$39216^2$&$17974\sqrt{2451}$\\
\bottomrule
\end{tabular}
\end{table}

The terms of the series decrease geometrically. If $C_s$ denotes $16$, $27$ or $64$ according to the type, then $K^J_n\,T_n(b,c)/m^n=O(\varrho^{\,n})$ with $\varrho=\max|C_s(b\pm2\sqrt c)/m|$ (Section~\ref{ss:notation}); the ratio $\varrho$ lies between $0.0007$ for (II7$'$) and $0.9984$ for (III13).

\subsection{Earlier work}\label{ss:earlier}
The results are compared with the following ones. Series of the shape \eqref{eq:shape} with a linear weight were introduced by Sun in \cite{Sun14}; his list \cite{SunList} contains the series (I1)--(I4), (II1)--(II12) and (III1)--(III13) with the factors \eqref{eq:K}. Chan, Wan and Zudilin \cite{CWZ13} proved (I1)--(I4), (II1)--(II12) and (III1)--(III5). They express $T_n(b,c)$ by a Legendre polynomial, apply a generating function of Brafman \cite{Bra51} to write the sum by means of the two numbers $F(x)$, $F(y)$ and their derivatives, and use the theory of modular forms and known series of Ramanujan type for $F^2$ to evaluate them; in two cases they also give ``companion series'', in which the derivative of the Legendre polynomial appears. Wan and Zudilin \cite{WZ12} extended Brafman's formula and treated the fourth and fifth groups of Sun's list, and Wan \cite{Wan14} obtained series for $1/\pi$ directly from Legendre's relation. For series with Ap\'ery-like numbers in place of \eqref{eq:K}, Wang and Yang \cite{WY22} proved many of Sun's conjectures by means of bimodular forms.

The thirty-six series of Theorems~\ref{t:A}, \ref{t:B} and~\ref{t:C} were stated as conjectures in \cite{Sun20}; (I5), (II13), (II14) and their companions were found by Sun in December~2019 \cite[Remarks~3.1 and~3.2]{Sun20}. We have not found a proof of any of them in the journal literature. The anonymous public collection \cite{Atlas}, whose notes were added between 20 and 23 December 2026, contains a note, \texttt{sun\_primed\_S\_zh.md}, which states the evaluations of all series of \cite[Conjectures~3.1--3.4]{Sun20}, among them these thirty-six, and proofs of (I5), (II13) and (II14). It outlines a derivation from transformations of the periods of the generating functions, a differentiation with respect to two parameters and a reduction with rational coefficients, and refers to other notes of the collection for the details. This outline is close in spirit to the transfer of periods used below. The proofs given here do not use that note.
Thirteen of the proofs given here use an evaluation of \cite{CWZ13} as an input, namely the series (I1)--(I4), (II10)--(II12), (III2) and (III5); the other twenty-three do not use any earlier evaluation. As for Theorem~\ref{t:D}, the series (III6)--(III13) are not among the series of \cite[Table~1]{CWZ13}, the last version of \cite{SunList} does not record a proof of them, and we have not found one elsewhere. The method also gives new proofs of fourteen series of \cite{CWZ13} and of the two companion series, and six series with shifted weights that are not in \cite{Sun20} (Section~\ref{s:remarks}).

\subsection{Method of proof}\label{ss:method}
Let $s=\frac12,\frac13,\frac14$ for the types $\mathrm I$, $\mathrm{II}$, $\mathrm{III}$ and $F(z)={}_2F_1(s,1-s;1;z)$. The proof has four steps, and Figure~\ref{fig:dep} shows how the statements depend on each other.

\emph{Step 1: three periods.} The generating functions of the three kinds of weights are combinations of $F$ and $F'$ with polynomial coefficients (Lemma~\ref{l:weights}). Brafman's formula, continued to the whole domain of convergence (Lemma~\ref{l:brafman}), then shows that every series \eqref{eq:shape} equals
\[
h\,F(x)F(y)+X\,F'(x)F(y)+Y\,F(x)F'(y)
\]
with explicit numbers $h$, $X$, $Y$, $x$, $y$ in the field generated by two square roots (Lemma~\ref{l:periods}). For five of the points $(b,c,m)$ the numbers $x$ and $y$ are complex conjugates and not real.

\emph{Step 2: correspondences.} The points $x$ and $y$ are not independent: they are values of one modular function at points of the upper half-plane that are related by an isogeny. We record a correspondence from $x$ to a point $Y$ by a \emph{leg}, that is, by three numbers $(\gamma,\nu,M)$ with $F(Y)=MF(x)$ and $\gamma F'(Y)=M(\nu F(x)+F'(x))$ (Definition~\ref{d:leg}). Legs of degree two and three come from seven hypergeometric transformations with a rational parameter (Lemma~\ref{l:families}); six are classical, and the seventh, a cubic transformation in signature~$4$, is derived from the classical cubic one. For the five non-real points the parameter is not real, and the transformations are continued along explicit segments on which the arguments avoid the cut $[1,\infty)$ (Lemma~\ref{l:complex}). Legs of degree $5$, $7$, $13$ and $17$ come from modular equations on $X_0(2)$ and $X_0(3)$, which are computed from $q$-expansions, and the correct branch is identified by a real-variable argument (Lemmas~\ref{l:modfun}--\ref{l:modleg}).

\emph{Step 3: four rules.} A leg from $x$ to $y$ expresses the three periods by $F(x)^2$ and $F(x)F'(x)$; a leg from $x$ to $1-y$ expresses $F(x)F'(y)$ by the other two periods and $1/\pi$, by the Wronskian of the Gauss equation (Proposition~\ref{p:transfer}). Consequently one leg transfers the value of a known series at the same point to any other weight that satisfies one linear condition (rules (R1) and (R2) of Corollary~\ref{c:rules}), and two legs, from $x$ to $y$ and from $x$ to $1-y$ or to $1-x$, give the value of a series without any input (rules (R3) and (R4)).

\emph{Step 4: verification.} For every series the linear condition and the value of the constant are identities between elements of a field $\Q(\sqrt{d_1},\dots,\sqrt{d_r})$, and they are verified by exact arithmetic (Section~\ref{s:proofs}). Three cases are worked out by hand: (I5), (II13) and (I1$'$).

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/dependencies.pdf}
\caption{Dependencies between the statements. Boxes with a grey background are results taken from the literature; dashed boxes are finite computations in exact arithmetic.}\label{fig:dep}
\end{figure}

\subsection{Organisation and conventions}\label{ss:org}
Section~\ref{s:periods} contains Step~1. Section~\ref{s:legs} defines legs and treats the seven transformations, including non-real parameters, and the Wronskian. Section~\ref{s:modular} treats the modular equations. Section~\ref{s:transfer} states and proves the four rules. Section~\ref{s:proofs} lists the data of the points, works out three examples and proves Theorems~\ref{t:A}--\ref{t:D}. Section~\ref{s:remarks} records by-products and remarks, and Section~\ref{s:code} describes the programs.

Throughout, $n$ is the summation index, $q=\ee^{2\pi\ii\tau}$, and $\sqrt{\,\cdot\,}$ of a positive number is positive. The function $F$ always denotes the principal branch on $\C\setminus[1,\infty)$; a prime on $F$ is the derivative. A point is referred to by the label of its series without primes, so that the point~I1 carries the series (I1), (I1$'$) and (I1$''$). The words ``verified by the program'' refer to the package described in Section~\ref{s:code}; exact verifications are computations with rational functions or with elements of multiquadratic number fields, and numerical checks are mentioned only as safeguards.

\section{From a series to three periods}\label{s:periods}
The first step of the proof turns a series \eqref{eq:shape} into a linear form in three products of values of the Gauss function and its derivative. It consists of three elementary computations with power series and of Brafman's formula.

\subsection{Notation}\label{ss:notation}
The types $\mathrm I$, $\mathrm{II}$, $\mathrm{III}$ correspond to $s=\frac12,\frac13,\frac14$, and to each of them we attach the numbers
\begin{equation}\label{eq:consts}
C_s=16,\ 27,\ 64,\qquad \ell=4\sin^2(\pi s)=4,\ 3,\ 2,\qquad q_s=s(1-s)=\tfrac14,\ \tfrac29,\ \tfrac3{16} .
\end{equation}
The Gauss function
\begin{equation}\label{eq:F}
F(z)=\Fh s(z)={}_2F_1(s,1-s;1;z)=\sum_{n=0}^{\infty}u_n z^n,\qquad u_n=\frac{(s)_n(1-s)_n}{n!^2},
\end{equation}
is holomorphic on $\C\setminus[1,\infty)$ and satisfies the Gauss equation, which we use in the two forms
\begin{equation}\label{eq:gauss}
z(1-z)F''+(1-2z)F'-q_sF=0,\qquad \bigl(z(1-z)F'\bigr)'=q_sF .
\end{equation}
The factors \eqref{eq:K} are $K^J_n=C_s^{\,n}u_n$. By Euler's integral, $F(z)$ is the mean of $(1-z\vartheta)^{-s}$ over a probability measure on $0<\vartheta<1$; since $s\le\frac12$, the number $(1-z\vartheta)^{-s}$ has positive real part for $z\notin[1,\infty)$, and therefore
\begin{equation}\label{eq:nozero}
\Rea F(z)>0\qquad(z\in\C\setminus[1,\infty)).
\end{equation}

For a continuous function $g$ on $[0,\pi]$ let $\mean g=\frac1\pi\int_0^\pi g(\theta)\,\dd\theta$. For real numbers $a$ and $w$ put $z=z(\theta)=a+\sqrt w\,\cos\theta$, where $\sqrt w=\ii\sqrt{|w|}$ if $w<0$. Since $\mean{\cos^{2i}\theta}=4^{-i}\binom{2i}i$ and the odd powers of the cosine have mean zero,
\begin{equation}\label{eq:zn}
\mean{z^n}=\sum_{i=0}^{\lfloor n/2\rfloor}\binom n{2i}\binom{2i}i\,a^{n-2i}\Bigl(\frac w4\Bigr)^{i},
\end{equation}
a polynomial in $a$ and $w$, and a comparison with \eqref{eq:T} gives
\begin{equation}\label{eq:aw}
\Bigl(\frac{C_s}{m}\Bigr)^{n}T_n(b,c)=\mean{z^n}\qquad\text{for}\quad a=\frac{C_sb}{m},\quad w=\frac{4C_s^2c}{m^2} .
\end{equation}
The maximum of $|z(\theta)|$ is $\varrho(a,w)=|a|+\sqrt w$ if $w\ge0$ and $\varrho(a,w)=\sqrt{a^2-w}$ if $w<0$. On the open set $\{\varrho<1\}\subset\R^2$ the function
\begin{equation}\label{eq:H}
H(a,w)=\mean{F(z)}=\sum_{n=0}^{\infty}u_n\mean{z^n}
\end{equation}
is real-analytic, and the series \eqref{eq:shape} is $\sum_n\omega(n)u_n\mean{z^n}$ at the point \eqref{eq:aw}; it converges absolutely when $\varrho<1$, because $|\mean{z^n}|\le\varrho^n$, and $u_n\le1$. Let
\begin{equation}\label{eq:DL}
D=a\frac{\partial}{\partial a}+2w\frac{\partial}{\partial w},\qquad L=\frac{\partial}{\partial a}.
\end{equation}
The polynomial \eqref{eq:zn} is homogeneous of degree $n$ when $a$ has weight $1$ and $w$ has weight $2$, and its derivative with respect to $a$ is $n\mean{z^{n-1}}$. Hence, for every function $g$ that is holomorphic in the unit disc,
\begin{equation}\label{eq:DLg}
D\mean{g(z)}=\mean{z\,g'(z)},\qquad L\mean{g(z)}=\mean{g'(z)}\qquad\text{on }\{\varrho<1\}.
\end{equation}

\subsection{The three weights}\label{ss:weights}
The quadratic numerators of Table~\ref{tab:I} have a special shape: each of them is $\su\,(2n-1)^2+\sv\,(1-3n)$ with
\begin{equation}\label{eq:uv}
(\su,\sv)=(25,-32),\ (9,-8),\ (5,-16),\ (11,-16),\ (1,-2)
\end{equation}
for (I1$''$), \dots, (I5$''$). This is what makes their generating function simple.

\begin{lemma}[Generating functions of the weights]\label{l:weights}
For $|z|<1$ and constants $d$, $e$, $\su$, $\sv$,
\begin{align}
\sum_{n=0}^{\infty}(dn+e)\,u_nz^n&=e\,F+d\,zF',\label{eq:w1}\\
\sum_{n=0}^{\infty}(dn+e)\frac{n}{n+1}\,u_nz^n&=(e-d)\,F+d\,zF'+\frac{d-e}{q_s}\,(1-z)F',\label{eq:w2}\\
\intertext{and, for $s=\frac12$,}
\sum_{n=0}^{\infty}\Bigl(\su+\frac{\sv\,(1-3n)}{(2n-1)^2}\Bigr)u_nz^n&=\su\,F+\sv\,(1-z)\,(F+zF').\label{eq:w3}
\end{align}
\end{lemma}
\begin{proof}
The first formula is clear. For the second, $(dn+e)\frac n{n+1}=dn+(e-d)+\frac{d-e}{n+1}$ and, by the second form of \eqref{eq:gauss},
\[
\sum_{n=0}^{\infty}\frac{u_nz^n}{n+1}=\frac1z\int_0^zF(\zeta)\,\dd\zeta=\frac{(1-z)F'(z)}{q_s}.
\]
For the third, let $s=\frac12$, so that $u_{n+1}/u_n=(n+\frac12)^2/(n+1)^2$, and let $g(z)=\sum_nu_nz^n/(2n-1)^2$. The coefficient of $z^n$ in $(1-z)F'$ is $(n+1)u_{n+1}-nu_n=u_n/(4(n+1))$, and the coefficient of $z^n$ in $g'$ is $(n+1)u_{n+1}/(2n+1)^2=u_n/(4(n+1))$; hence $g'=(1-z)F'$. The coefficient of $z^n$ in $(1-z)F+4z(1-z)F'$ is
\[
(4n+1)u_n-(4n-3)u_{n-1}=u_n\,\frac{(4n+1)(2n-1)^2-4n^2(4n-3)}{(2n-1)^2}=\frac{u_n}{(2n-1)^2};
\]
hence $g=(1-z)F+4z(1-z)F'$. The left-hand side of \eqref{eq:w3} is $\su F+\sv(g-3zg')=\su F+\sv(1-z)(F+zF')$.
\end{proof}

\begin{lemma}[The series as a combination of $H$, $DH$ and $LH$]\label{l:hjl}
Let $\varrho(a,w)<1$ and $t^2=a^2-w$. For each of the three weights $\omega$ of Lemma~\textup{\ref{l:weights}},
\begin{equation}\label{eq:hjl}
\sum_{n=0}^{\infty}\omega(n)\,u_n\mean{z^n}=h\,H+j\,DH+l\,LH,
\end{equation}
where
\begin{equation}\label{eq:hjlvalues}
(h,j,l)=(e,\ d,\ 0),\qquad \Bigl(e-d,\ d-\frac{d-e}{q_s},\ \frac{d-e}{q_s}\Bigr),\qquad \bigl(\su+\sv(1-a),\ \sv(1-2a),\ \sv\,t^2\bigr)
\end{equation}
for the weights \eqref{eq:w1}, \eqref{eq:w2} and \eqref{eq:w3}, respectively.
\end{lemma}
\begin{proof}
The series $\sum_n\omega(n)u_nz^n$ converges uniformly on $|z|\le\varrho$, so its mean is the left-hand side of \eqref{eq:hjl}. By \eqref{eq:DLg}, $\mean{zF'}=DH$ and $\mean{(1-z)F'}=LH-DH$, which gives the first two cases. For the third, an integration by parts gives, for $g$ holomorphic in the unit disc,
\[
\mean{(z-a)\,g(z)}=\frac1\pi\int_0^\pi\sqrt w\cos\theta\;g(z)\,\dd\theta=\frac1\pi\int_0^\pi w\sin^2\theta\;g'(z)\,\dd\theta=\mean{\bigl(w-(z-a)^2\bigr)g'(z)} .
\]
Therefore $\mean{(1-z)F}=(1-a)H-\mean{(w-(z-a)^2)F'}$ and
\begin{align*}
\mean{(1-z)(F+zF')}&=(1-a)H+\mean{\bigl(z-z^2-w+(z-a)^2\bigr)F'}\\
&=(1-a)H+(1-2a)\,DH+(a^2-w)\,LH.\qedhere
\end{align*}
\end{proof}

\subsection{Brafman's formula}\label{ss:brafman}
Brafman \cite{Bra51} proved that, for a complex number $v$ and all sufficiently small $|T|$,
\begin{equation}\label{eq:brafman}
\sum_{n=0}^{\infty}u_n\,P_n(v)\,T^n=F\Bigl(\frac{1-\rho-T}{2}\Bigr)F\Bigl(\frac{1-\rho+T}{2}\Bigr),\qquad \rho=(1-2vT+T^2)^{1/2},
\end{equation}
where $P_n$ is the Legendre polynomial and $\rho$ is the branch with value $1$ at $T=0$; see also \cite[Proposition~1]{CWZ13} and \cite{WZ12}, where \eqref{eq:brafman} is derived from Bailey's factorisation of a special Appell function. By Laplace's integral, $P_n(v)=\mean{(v+\sqrt{v^2-1}\cos\theta)^n}$. The following lemma states \eqref{eq:brafman} in the variables $(a,w)$ on the whole domain of convergence. Let
\begin{equation}\label{eq:W}
\cW=\{(a,w)\in\R^2:\ \varrho(a,w)<1,\ a^2\ne w\}.
\end{equation}

\begin{lemma}[Brafman's formula on $\cW$]\label{l:brafman}
Let $(a,w)\in\cW$, let $t$ be one of the square roots of $a^2-w$, and let
\begin{equation}\label{eq:xy}
\rho=\sqrt{(1-a)^2-w},\qquad x=\frac{1-\rho-t}{2},\qquad y=\frac{1-\rho+t}{2}.
\end{equation}
Then $(1-a)^2-w>0$, the numbers $x$ and $y$ lie in $\C\setminus[1,\infty)$, and
\begin{equation}\label{eq:HFF}
H(a,w)=F(x)\,F(y).
\end{equation}
If $a^2>w$ then $x$ and $y$ are real; if $a^2<w$ they are complex conjugates and not real.
\end{lemma}
\begin{proof}
If $w\ge0$ then $(1-a)^2-w=(1-a-\sqrt w)(1-a+\sqrt w)$ and both factors are positive because $|a|+\sqrt w<1$; if $w<0$ the claim is clear. If $a^2>w$ then $t$ is real with $|t|<1$: indeed $|t|\le|a|<1$ for $w\ge0$ and $|t|=\varrho<1$ for $w<0$. Hence $x$ and $y$ are real and at most $\frac12(1-\rho+|t|)<1$. If $a^2<w$ then $t$ is purely imaginary and not zero, so $x$ and $y$ are complex conjugates with imaginary parts $\mp t/(2\ii)$.

For $0\le\kappa\le1$ the point $(\kappa a,\kappa^2w)$ satisfies $\varrho(\kappa a,\kappa^2w)=\kappa\varrho(a,w)$, and for $\kappa>0$ it lies in $\cW$; let $\rho_\kappa,x_\kappa,y_\kappa$ be the numbers \eqref{eq:xy} at this point, with the square root $\kappa t$. By Laplace's integral with $v=a/t$ and by \eqref{eq:zn}, $\mean{(\kappa a+\kappa\sqrt w\cos\theta)^n}=(\kappa t)^nP_n(a/t)$, so that $H(\kappa a,\kappa^2w)=\sum_nu_nP_n(a/t)(\kappa t)^n$; moreover $1-2v\,\kappa t+(\kappa t)^2=(1-\kappa a)^2-\kappa^2w=\rho_\kappa^2$. Thus \eqref{eq:brafman} with $T=\kappa t$ is the identity $H(\kappa a,\kappa^2w)=F(x_\kappa)F(y_\kappa)$ for all sufficiently small $\kappa>0$. Both sides are real-analytic functions of $\kappa\in[0,1]$: the left-hand side is a power series in $\kappa$ with radius of convergence at least $1/\varrho(a,w)>1$, and on the right $\rho_\kappa>0$ and $x_\kappa,y_\kappa\notin[1,\infty)$ by the first part of the proof. Hence the identity holds for $\kappa=1$.
\end{proof}

The numbers $x$ and $y$ are characterised by $y-x=t$ and $x+y-2xy=a$; moreover $\rho=1-x-y$. Replacing $y$ by $1-y$ exchanges $\rho$ and $t$ and replaces $a$ by $1-a$; we call this the \emph{reflection} of the point. On each connected component of $\cW$ the square root $t$ can be chosen as a real-analytic function, and then $x$ and $y$ are real-analytic, with complex values where $a^2<w$.

\begin{lemma}[Three periods]\label{l:periods}
Let $(a,w)\in\cW$ and $x,y,\rho,t$ as in Lemma~\textup{\ref{l:brafman}}, and put
\begin{equation}\label{eq:Pi}
\Pi_0=F(x)F(y),\qquad \Pi_1=F'(x)F(y),\qquad \Pi_2=F(x)F'(y).
\end{equation}
Then $DH=\Pi_1\,Dx+\Pi_2\,Dy$ and $LH=\Pi_1\,Lx+\Pi_2\,Ly$ with
\begin{equation}\label{eq:Dxy}
Dx,\ Dy=\frac{a-t^2}{2\rho}\mp\frac t2,\qquad Lx,\ Ly=\frac{1-a}{2\rho}\mp\frac{a}{2t},
\end{equation}
the upper signs belonging to $x$. Consequently every series \eqref{eq:hjl} is
\begin{equation}\label{eq:form}
\sum_{n=0}^{\infty}\omega(n)\,u_n\mean{z^n}=h\,\Pi_0+X\,\Pi_1+Y\,\Pi_2,\qquad X=j\,Dx+l\,Lx,\quad Y=j\,Dy+l\,Ly .
\end{equation}
\end{lemma}
\begin{proof}
Since $t^2=a^2-w$ and $\rho^2=1-2a+t^2$, one has $Dt=t$, $Lt=a/t$, $D\rho=(t^2-a)/\rho$ and $L\rho=-(1-a)/\rho$, which gives \eqref{eq:Dxy}. The identity \eqref{eq:HFF} holds on the open set $\cW$, so it may be differentiated, and \eqref{eq:form} follows from Lemma~\ref{l:hjl}.
\end{proof}

We call $(h,X,Y)$ the \emph{coordinates} of the series. For the points \eqref{eq:aw} they lie in the field $\Q(t,\rho)$, which is generated by at most two square roots of rational numbers (Table~\ref{tab:points}). The three numbers \eqref{eq:Pi} are transcendental in general; the content of the theorems is that for the particular weights and points the combination \eqref{eq:form} is an algebraic multiple of $1/\pi$.

\section{Correspondences with a rational parameter}\label{s:legs}
The second step records the algebraic relations between $x$ and $y$. The relevant notion is local: it involves the values of $F$ and $F'$ at two points and three numbers.

\subsection{Legs}\label{ss:legs}
The following definition isolates what a correspondence contributes to the evaluation of a series.

\begin{definition}[Leg]\label{d:leg}
Let $x$ and $Y$ be points of $\C\setminus[1,\infty)$. A \emph{leg from $x$ to $Y$} is a triple $(\gamma,\nu,M)$ of complex numbers with $\gamma M\ne0$ such that
\begin{equation}\label{eq:leg}
F(Y)=M\,F(x),\qquad \gamma\,F'(Y)=M\,\bigl(\nu\,F(x)+F'(x)\bigr).
\end{equation}
The numbers $\gamma$, $\nu$ and $M$ are called the \emph{slope}, the \emph{shift} and the \emph{multiplier} of the leg.
\end{definition}

\begin{lemma}[Legs from a family]\label{l:legfam}
Let $\Omega$ be a domain in $\C$ or an open interval of\/ $\R$, let $\varphi,\psi$ be holomorphic, respectively real-analytic, functions on $\Omega$ with values in $\C\setminus[1,\infty)$, and let $\mu$ be a function of the same kind without zeros such that
\begin{equation}\label{eq:family}
F(\psi(k))=\mu(k)\,F(\varphi(k))\qquad(k\in\Omega).
\end{equation}
If $k_0\in\Omega$ and $\varphi'(k_0)\psi'(k_0)\ne0$, then
\begin{equation}\label{eq:legfam}
(\gamma,\nu,M)=\Bigl(\frac{\psi'(k_0)}{\varphi'(k_0)},\ \frac{\mu'(k_0)}{\mu(k_0)\,\varphi'(k_0)},\ \mu(k_0)\Bigr)
\end{equation}
is a leg from $\varphi(k_0)$ to $\psi(k_0)$.
\end{lemma}
\begin{proof}
The first equation of \eqref{eq:leg} is \eqref{eq:family} at $k_0$. Differentiating \eqref{eq:family} gives $F'(\psi)\psi'=\mu'F(\varphi)+\mu\varphi'F'(\varphi)$; dividing by $\varphi'(k_0)$ gives the second equation.
\end{proof}

In other words, $\gamma=\dd Y/\dd x$ and $\nu=\dd\log M/\dd x$ along the curve $k\mapsto(\varphi(k),\psi(k))$.

\subsection{Seven transformations}\label{ss:families}
The legs of degree two and three used below come from the seven families of Table~\ref{tab:families}. In each of them $\varphi$ and $\psi$ are rational functions of a parameter, both vanish at a base point $k_*$, where $\psi$ has a simple zero and $\varphi$ a zero of order $N\in\{2,3\}$, and $\mu^2$ is a rational function with $\mu(k_*)=1$.

\begin{table}[ht]
\centering
\caption{Seven families $\Fh s(\psi)=\mu\,\Fh s(\varphi)$. The parameter is called $h$, $p$, $k$, $v$ or $r$; $I$ is the interval of validity and $k_*$ the base point; the last two columns show that $\varphi<1$ and $\psi<1$ on $I$.}\label{tab:families}
\smallskip
\footnotesize\setlength{\tabcolsep}{3.6pt}\renewcommand{\arraystretch}{1.75}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
&$s$&$N$&$\varphi$&$\psi$&$\mu$&$I$&$k_*$&$1-\varphi$&$1-\psi$\\
\midrule
$(\LL)$&$\frac12$&$2$&$\bigl(\frac{1-h}{1+h}\bigr)^2$&$1-h^2$&$\frac{2}{1+h}$&$h>0$&$1$&$\frac{4h}{(1+h)^2}$&$h^2$\\
$(\Ls)$&$\frac12$&$2$&$-\frac{(1-h)^2}{4h}$&$1-h^2$&$h^{-1/2}$&$h>0$&$1$&$\frac{(1+h)^2}{4h}$&$h^2$\\
$(\Ctwo)$&$\frac12$&$3$&$\frac{p^3(2+p)}{1+2p}$&$\frac{p(2+p)^3}{(1+2p)^3}$&$1+2p$&$-\frac12<p<1$&$0$&$\frac{(1-p)(1+p)^3}{1+2p}$&$\frac{(1-p)^3(1+p)}{(1+2p)^3}$\\
$(\Qthree)$&$\frac13$&$2$&$\frac{k^2(k+3)}{4}$&$\frac{k(k+3)^2}{2(1+k)^3}$&$1+k$&$-1<k<1$&$0$&$\frac{(1-k)(k+2)^2}{4}$&$\frac{(1-k)^2(k+2)}{2(1+k)^3}$\\
$(\Cthree)$&$\frac13$&$3$&$p^3$&$1-\bigl(\frac{1-p}{1+2p}\bigr)^3$&$1+2p$&$-\frac12<p<1$&$0$&$1-p^3$&$\bigl(\frac{1-p}{1+2p}\bigr)^3$\\
$(\Qfour)$&$\frac14$&$2$&$\frac{v^2}{(2-v)^2}$&$\frac{4v}{(1+v)^2}$&$\sqrt{\frac{2(1+v)}{2-v}}$&$-1<v<1$&$0$&$\frac{4(1-v)}{(2-v)^2}$&$\bigl(\frac{1-v}{1+v}\bigr)^2$\\
$(\Cfour)$&$\frac14$&$3$&$\frac{r^3(r+4)}{(r^2+2r-2)^2}$&$\frac{r(r+4)^3}{(r^2-10r-2)^2}$&$\sqrt{\frac{r^2-10r-2}{r^2+2r-2}}$&$5-3\sqrt3<r<\frac12$&$0$&$\frac{4(1-2r)}{(r^2+2r-2)^2}$&$\frac{4(1-2r)^3}{(r^2-10r-2)^2}$\\
\bottomrule
\end{tabular}
\end{table}

The proof that these families satisfy \eqref{eq:family} uses the following computation, which is valid for any $s$.

\begin{lemma}[Pull-back of the Gauss equation]\label{l:pullback}
Let $J$ be a non-constant rational function, $\lambda$ a rational function, and let $\beta$ be a non-vanishing holomorphic function on a simply connected domain with $\beta'/\beta=\lambda$, on which $J$ is holomorphic with $J'\ne0$ and $J\ne0,1$. If\/ $f$ is a solution of \eqref{eq:gauss} near the values of $J$, then $W(k)=\beta(k)\,f(J(k))$ satisfies $W''+\cP W'+\cQ W=0$ with
\begin{equation}\label{eq:PQ}
\cP=\cP_J-2\lambda,\quad \cQ=\cQ_J-\cP_J\lambda+\lambda^2-\lambda',\qquad
\cP_J=\frac{(1-2J)J'}{J(1-J)}-\frac{J''}{J'},\quad \cQ_J=-\frac{q_s\,J'^2}{J(1-J)}.
\end{equation}
\end{lemma}
\begin{proof}
Let $g=f\circ J$. Then $g'=f'(J)J'$ and $g''=f''(J)J'^2+f'(J)J''$; eliminating $f''(J)$ by \eqref{eq:gauss} gives $g''+\cP_Jg'+\cQ_Jg=0$. Substituting $g=W/\beta$, $g'=(W'-\lambda W)/\beta$ and $g''=(W''-2\lambda W'+(\lambda^2-\lambda')W)/\beta$ gives the claim.
\end{proof}

\begin{lemma}[The seven families]\label{l:families}
For each row of Table~\textup{\ref{tab:families}} and every $k$ in the interval $I$ one has $\varphi(k)<1$, $\psi(k)<1$, $\mu(k)>0$,
\begin{equation}\label{eq:fam}
\Fh s(\psi(k))=\mu(k)\,\Fh s(\varphi(k))
\end{equation}
and
\begin{equation}\label{eq:multformula}
\mu^2=N\,\frac{\psi'}{\varphi'}\cdot\frac{\varphi\,(1-\varphi)}{\psi\,(1-\psi)} .
\end{equation}
\end{lemma}
\begin{proof}
The last two columns of the table, which are identities between rational functions, show that $1-\varphi$ and $1-\psi$ are positive on $I$; for $(\Cfour)$ note that $r^2+2r-2$ and $r^2-10r-2$ are negative for $5-3\sqrt3<r<\sqrt3-1$, so that also $\mu^2>0$. Thus both sides of \eqref{eq:fam} are real-analytic on $I$.

Apply Lemma~\ref{l:pullback} to $(J,\lambda)=(\varphi,0)$ and to $(J,\lambda)=(\psi,-\mu'/\mu)$, where $\mu'/\mu=(\mu^2)'/(2\mu^2)$ is a rational function. In each of the seven cases the two pairs $(\cP,\cQ)$ coincide; this is an identity between rational functions of the parameter, verified by the program. Hence $F(\varphi)$ and $F(\psi)/\mu$ satisfy the same equation $W''+\cP W'+\cQ W=0$ wherever both are defined. At the base point $\psi$ has a simple zero and $\mu=1$, so $\cP=(k-k_*)^{-1}+O(1)$ and $\cQ=O((k-k_*)^{-1})$: the point $k_*$ is a regular singular point with the double exponent $0$, and the solutions that are holomorphic at $k_*$ form a one-dimensional space. Both $F(\varphi(k))$ and $F(\psi(k))/\mu(k)$ are holomorphic at $k_*$ with the value $1$. Therefore they coincide near $k_*$, and on $I$ by analytic continuation.

The equality of the two functions $\cP$ reads $(\log\frac{\varphi(1-\varphi)}{\varphi'})'=(\log\frac{\psi(1-\psi)}{\psi'})'+(\log\mu^2)'$, so that $\mu^2=c\,\psi'\varphi(1-\varphi)/(\varphi'\psi(1-\psi))$ with a constant $c$. As $k\to k_*$ the quotient $\psi'\varphi/(\varphi'\psi)$ tends to $1/N$, because $\varphi$ vanishes to the order $N$ and $\psi$ to the order $1$; hence $c=N$.
\end{proof}

\begin{remark}[Sources]\label{r:sources}
The family $(\LL)$ is Landen's transformation of the complete elliptic integral of the first kind, and $(\Ls)$ is obtained from it by Pfaff's transformation $\Fh{1/2}(z)=(1-z)^{-1/2}\Fh{1/2}(z/(z-1))$ \cite[\S\S15.8, 19.8]{DLMF}. The family $(\Ctwo)$ is the parametric form of the classical modular equation of degree three, in the form \cite[(22)]{CWZ13}. The families $(\Qthree)$ and $(\Cthree)$ belong to the theory of signature~$3$ of Ramanujan and the Borweins, and $(\Qfour)$ to the theory of signature~$4$ \cite{BB91,BBG95}. We have not found $(\Cfour)$ in this form in the literature. It follows from $(\Ctwo)$ and the quadratic transformation $\Fh{1/4}(\lambda^2/(2-\lambda)^2)=(1-\frac\lambda2)^{1/2}\,\Fh{1/2}(\lambda)$ \cite[\S15.8(iii)]{DLMF}: if $\lambda_1$ and $\lambda_2$ denote the functions $\varphi$ and $\psi$ of $(\Ctwo)$, then
\[
\varphi_{\Cfour}(r)=\frac{\lambda_1^2}{(2-\lambda_1)^2},\qquad \psi_{\Cfour}(r)=\frac{\lambda_2^2}{(2-\lambda_2)^2},\qquad \mu_{\Cfour}(r)^2=(1+2p)^2\,\frac{2-\lambda_2}{2-\lambda_1}
\]
for $r=p^2/(1+p)$.
The parameter $r$ is invariant under the involution $p\mapsto-p/(1+p)$, which replaces $\lambda_i$ by $\lambda_i/(\lambda_i-1)$. This derivation covers $0\le r<\frac12$; negative values of $r$, which correspond to negative arguments $\varphi$ and $\psi$ and are needed for the point III2, are covered by Lemma~\ref{l:families}.
\end{remark}

\subsection{Non-real parameters}\label{ss:complex}
At the five points with non-real $x$ and $y$ the parameter of the relevant family is not real. The identity \eqref{eq:fam} remains true there, with the principal branches, because the parameter can be joined to the base point by a path along which the two arguments stay away from the cut $[1,\infty)$. The next lemma makes this explicit. Since $F(\bar z)=\conj{F(z)}$, each statement also holds for the complex conjugate parameter.

\begin{lemma}[Continuation to non-real parameters]\label{l:complex}
\begin{enumerate}
\item[(a)] $(\LL)$ holds for all $h$ with $\Rea h>0$.
\item[(b)] $(\Qfour)$ holds for all $v$ with $|v|<1$, with the branch of $\mu$ that has positive real part.
\item[(c)] $(\Cthree)$ holds in a neighbourhood of every point $p_0$ such that
\begin{equation}\label{eq:condC3}
|p_0|<1,\qquad 0<\Ima p_0<\sqrt3\,\Rea p_0,\qquad \frac{1-p_0}{1+2p_0}=\conj{p_0}.
\end{equation}
\item[(d)] $(\Qthree)$ holds in a neighbourhood of every point $k_0$ such that
\begin{equation}\label{eq:condQ3}
0<\Ima k_0<\sqrt3\,\Rea k_0,\qquad |k_0|^2<7,\qquad \Ima\psi(k_0)>0 .
\end{equation}
\end{enumerate}
In every case both sides of \eqref{eq:fam} are holomorphic near the parameter, so that Lemma~\textup{\ref{l:legfam}} applies.
\end{lemma}
\begin{proof}
In each case we exhibit a connected open set, containing the base point and the parameter, on which $\varphi$ and $\psi$ are holomorphic with values in $\C\setminus[1,\infty)$ and $\mu$ is holomorphic; then both sides of \eqref{eq:fam} are holomorphic on this set and agree near the base point by Lemma~\ref{l:families}, hence everywhere on it.

(a) Let $\Rea h>0$. Then $|(1-h)/(1+h)|<1$, so $\varphi$ lies in the unit disc, and $\psi=1-h^2\in[1,\infty)$ would mean $h^2\le0$, that is $\Rea h=0$. The half-plane contains the base point $h=1$.

(b) Let $|v|<1$. Then $|v|<|2-v|$, so $\varphi$ lies in the unit disc. If $\psi=1-(\frac{1-v}{1+v})^2\in[1,\infty)$ then $(1-v)/(1+v)$ is purely imaginary, which means $|v|=1$. Finally $1+v$ and $1-\frac v2$ have positive real parts, so $\mu^2$ is not a negative real number or zero, and the square root with positive real part is holomorphic on the disc and equals $1$ at $v=0$.

(c) Let $p_0$ satisfy \eqref{eq:condC3} and consider the segment $p=\kappa p_0$, $0\le\kappa\le1$. There $|\varphi|=|p|^3<1$. Let $\sigma(\kappa)=(1-\kappa p_0)/(1+2\kappa p_0)$, so that $\psi=1-\sigma^3$. The numbers $1-\kappa p_0$ and $1+2\kappa p_0$ have positive real parts, because $|p_0|<1$ and $\Rea p_0>0$; with principal arguments, $\vartheta(\kappa)=\arg(1-\kappa p_0)-\arg(1+2\kappa p_0)$ is a continuous determination of $\arg\sigma(\kappa)$ with $\vartheta(0)=0$. Its derivative is $-\Ima p_0\,|1-\kappa p_0|^{-2}-2\,\Ima p_0\,|1+2\kappa p_0|^{-2}<0$. Hence $\vartheta$ decreases, $\vartheta(1)\in(-\pi,0)$, and $\vartheta(1)$ is an argument of $\sigma(1)=\conj{p_0}$, so that $\vartheta(1)=-\arg p_0>-\pi/3$. Thus $-\pi/3<\vartheta(\kappa)\le0$, so that the number $\sigma(\kappa)^3$, which is not zero, is not a negative real number, and $\psi=1-\sigma^3\notin[1,\infty)$ on the segment. Moreover $\mu=1+2p$ does not vanish there. A neighbourhood of the segment has the required properties.

(d) Let $k_0$ satisfy \eqref{eq:condQ3}, let $\phi_0=\arg k_0\in(0,\pi/3)$, and consider $k=\kappa k_0$, $0<\kappa\le1$. Since $0<\arg(3+k)<\arg k=\phi_0$, the argument of $\varphi=\frac14k^2(k+3)$ lies between $2\phi_0$ and $3\phi_0<\pi$; hence $\Ima\varphi>0$. Next,
\[
g(\kappa)=\phi_0+2\arg(3+\kappa k_0)-3\arg(1+\kappa k_0)
\]
is a continuous determination of the argument of $\psi=k(k+3)^2/(2(1+k)^3)$, and $\frac{\dd}{\dd\kappa}\arg(c+\kappa k_0)=c\,\Ima k_0/|c+\kappa k_0|^2$ for $c>0$ gives
\[
g'(\kappa)=3\,\Ima k_0\;\frac{\kappa^2|k_0|^2-2\kappa\,\Rea k_0-7}{|3+\kappa k_0|^2\,|1+\kappa k_0|^2}<0 .
\]
So $g$ decreases from $g(0^+)=\phi_0$ to $g(1)$. Now $g(1)>\phi_0-3\arg(1+k_0)>-2\phi_0>-\pi$ and $g(1)<\phi_0<\pi/3$, and $g(1)$ is an argument of $\psi(k_0)$, which lies in the upper half-plane; hence $0<g(1)<\pi/3$. Therefore $0<g(\kappa)<\pi$ and $\Ima\psi>0$ on the segment. Together with a small disc around $k=0$ on which $|\varphi|,|\psi|<1$, a neighbourhood of the segment has the required properties.
\end{proof}

\subsection{The Wronskian}\label{ss:wronskian}
The number $\pi$ enters through the following classical identity, which is equivalent to Legendre's relation when $s=\frac12$.

\begin{lemma}[Wronskian]\label{l:wronskian}
For $u\in\C\setminus\bigl((-\infty,0]\cup[1,\infty)\bigr)$,
\begin{equation}\label{eq:wr}
F(u)\,F'(1-u)+F'(u)\,F(1-u)=\frac{\sin\pi s}{\pi\,u(1-u)} .
\end{equation}
\end{lemma}
\begin{proof}
The Gauss equation \eqref{eq:gauss} is invariant under $u\mapsto1-u$, so $F(u)$ and $F(1-u)$ are two solutions on the doubly cut plane, which is simply connected; the negative of the left-hand side of \eqref{eq:wr} is their Wronskian, and by Abel's formula its product with $u(1-u)$ is constant. As $u\to0^+$, $F(u)\to1$ and $F'(u)\to q_s$, while $F(1-u)=-\frac{\sin\pi s}{\pi}\log u+O(1)$ and $F'(1-u)=\frac{\sin\pi s}{\pi u}+O(\log u)$ by the expansion of ${}_2F_1(a,b;a+b;\cdot)$ at $1$ \cite[(15.8.10)]{DLMF} and $\Gamma(s)\Gamma(1-s)=\pi/\sin\pi s$. Hence the constant is $\sin(\pi s)/\pi$.
\end{proof}

\section{Legs from modular equations}\label{s:modular}
For correspondences of degree $5$, $7$, $13$ and $17$ there is no rational parametrisation, the corresponding modular curves having positive genus, and the legs are obtained from modular equations. Only the signatures $s=\frac13$ and $s=\frac14$, that is the levels $\ell=3$ and $\ell=2$, and only points on the positive imaginary axis are needed.

\subsection{Two modular functions}\label{ss:modfun}
Let $\ell\in\{2,3\}$, let $s=\frac14$ for $\ell=2$ and $s=\frac13$ for $\ell=3$, and let $C=C_s$, so that $C=64$ or $27$ and $C^2=\ell^{12/(\ell-1)}$. For $\tau$ in the upper half-plane $\HH$ and $q=\ee^{2\pi\ii\tau}$ let
\begin{equation}\label{eq:U}
\sU(\tau)=\Bigl(\frac{\eta(\tau)}{\eta(\ell\tau)}\Bigr)^{24/(\ell-1)}=q^{-1}\prod_{j\ge1,\ \ell\,\nmid\, j}(1-q^j)^{24/(\ell-1)},\qquad \sff(\tau)=\frac{C}{C+\sU(\tau)},
\end{equation}
where $\eta$ is the Dedekind eta function. The function $\sU$ is invariant under $\Gamma_0(\ell)$, holomorphic and without zeros in $\HH$, and has integer $q$-coefficients and a simple pole at the cusp $\infty$; from $\eta(-1/\tau)=\sqrt{-\ii\tau}\,\eta(\tau)$ one gets $\sU(-1/(\ell\tau))=C^2/\sU(\tau)$, so that $\sU$ vanishes at the cusp $0$ and
\begin{equation}\label{eq:fricke}
\sff\bigl(-1/(\ell\tau)\bigr)=1-\sff(\tau).
\end{equation}
Thus $\sU$ is a coordinate on the curve $X_0(\ell)$, which has genus zero and the two cusps $\infty$ and $0$; see \cite[Chapter~4]{Apo90}. The function $\sff$ is the function $t_\ell$ of \cite[(8)]{CWZ13}.

\begin{lemma}\label{l:modfun}
The map $T\mapsto\sff(\ii T)$ is a decreasing bijection from $(0,\infty)$ onto $(0,1)$. If $x=\sff(\ii T)$, then
\begin{equation}\label{eq:inv}
T=\frac{F(1-x)}{\sqrt\ell\,F(x)},
\end{equation}
and on the positive imaginary axis
\begin{equation}\label{eq:dq}
q\,\frac{\dd\sff}{\dd q}=\sff\,(1-\sff)\,F(\sff)^2 .
\end{equation}
\end{lemma}
\begin{proof}
For $\tau=\ii T$ the product \eqref{eq:U} is positive, so $0<\sff(\ii T)<1$. The relation \eqref{eq:inv} is the inversion formula of the theories of signature $4$ and $3$: see \cite[(8), (9)]{CWZ13} and the references given there, in particular \cite{BB91,BBG95}; for $\ell=2$ it also follows from the classical formula $\tau=\ii\,\Fh{1/2}(1-\lambda)/\Fh{1/2}(\lambda)$ for the modular lambda function $\lambda$ with nome $\ee^{\pi\ii\tau}$, because $\sff=\lambda^2/(2-\lambda)^2$, $1-\sff=4(1-\lambda)/(2-\lambda)^2$, and $\Fh{1/4}(v^2/(2-v)^2)=(1-\frac v2)^{1/2}\Fh{1/2}(v)$, $\Fh{1/4}(4v/(1+v)^2)=(1+v)^{1/2}\Fh{1/2}(v)$ for $0\le v<1$ \cite[\S15.8(iii)]{DLMF}. By Lemma~\ref{l:wronskian} the function $\Theta(x)=F(1-x)/(\sqrt\ell\,F(x))$ on $(0,1)$ has the derivative
\[
\Theta'(x)=-\frac{\sin\pi s}{\sqrt\ell\;\pi\,x(1-x)F(x)^2}=-\frac{1}{2\pi\,x(1-x)F(x)^2}<0,
\]
because $\sin\pi s=\sqrt\ell/2$, and it tends to $+\infty$ as $x\to0$ and to $0$ as $x\to1$. So $\Theta$ is a decreasing bijection from $(0,1)$ onto $(0,\infty)$, and \eqref{eq:inv} says that $T\mapsto\sff(\ii T)$ is its inverse. Since $q=\ee^{-2\pi T}$, the formula for $\Theta'$ is \eqref{eq:dq}.
\end{proof}

\subsection{Modular equations}\label{ss:Phi}
Let $N$ be a prime different from $\ell$ and
\begin{equation}\label{eq:Phip}
\Phi_N(\sU(\tau),V)=\bigl(V-\sU(N\tau)\bigr)\prod_{j=0}^{N-1}\Bigl(V-\sU\Bigl(\frac{\tau+j}{N}\Bigr)\Bigr).
\end{equation}
The $N+1$ matrices $\bigl(\begin{smallmatrix}N&0\\0&1\end{smallmatrix}\bigr)$ and $\bigl(\begin{smallmatrix}1&j\\0&N\end{smallmatrix}\bigr)$ represent the classes of integral matrices of determinant $N$ modulo left multiplication by $\mathrm{SL}_2(\Z)$. If $A$ is one of them and $g\in\Gamma_0(\ell)$, then $Ag=g'A'$ with another one $A'$ and $g'\in\mathrm{SL}_2(\Z)$; the lower left entry of $Ag$ is divisible by $\ell$, and it equals the lower left entry of $g'$ times the upper left entry of $A'$, which is $1$ or $N$; hence $g'\in\Gamma_0(\ell)$. Therefore the coefficients of \eqref{eq:Phip} with respect to $V$ are invariant under $\Gamma_0(\ell)$ and holomorphic in $\HH$. Each of the matrices maps the cusp $0$ to a rational number whose denominator is prime to $\ell$, that is, to a cusp equivalent to $0$, where $\sU$ vanishes; so the coefficients are bounded at the cusp $0$. At $\infty$ the factor $\sU(N\tau)$ has a pole of order $N$ in $q$ and each of the other $N$ factors a pole of order $1/N$. Consequently every coefficient is a polynomial in $\sU$ of degree at most $N+1$. Its $q$-coefficients are integers: those of the individual factors are algebraic integers of the field of $N$-th roots of unity, multiplied by powers of $q^{1/N}$, and the Galois group of this field permutes the factors. Since $\sU=q^{-1}+\cdots$ has integer coefficients, $\Phi_N(U,V)\in\Z[U,V]$; it is monic of degree $N+1$ in $V$. Write
\begin{equation}\label{eq:Pp}
P_N(X,Y)=(XY)^{N+1}\,\Phi_N\Bigl(\frac{C(1-X)}{X},\ \frac{C(1-Y)}{Y}\Bigr),
\end{equation}
so that $P_N(\sff(\tau),\sff(\tau'))=0$ whenever $\sU(\tau')$ is a root of $\Phi_N(\sU(\tau),\cdot)$. The polynomials depend on $\ell$; the eight pairs $(\ell,N)$ with $\ell\in\{2,3\}$ and $N\in\{5,7,13,17\}$ are needed.

\begin{lemma}[Choice of the branch]\label{l:branch}
Let $N\ge5$ be a prime, let $x=\sff(\ii T)$ with $T>0$, and let $Y_0\in(x,1)$ be a simple root of the polynomial $P_N(x,\,\cdot\,)$. Then $Y_0=\sff(\ii T/N)$.
\end{lemma}
\begin{proof}
The roots of $P_N(x,\cdot)$ in $(0,1)$ correspond to the positive roots $V=C(1-Y)/Y$ of $\Phi_N(\sU(\ii T),\cdot)$, with multiplicities. The roots of the latter are $\sU(\ii NT)$, $\sU(\ii T/N)$ and the numbers $\sU((\ii T+j)/N)$ for $1\le j\le N-1$. Since $\sU$ has real $q$-coefficients, the values for $j$ and $N-j$ are complex conjugate, and $j\ne N-j$; a real value among them is therefore a multiple root. Hence a simple root in $(0,1)$ is $\sff(\ii NT)$ or $\sff(\ii T/N)$, and $\sff(\ii NT)<\sff(\ii T)=x$ by Lemma~\ref{l:modfun}.
\end{proof}

\begin{lemma}[Modular legs]\label{l:modleg}
In the situation of Lemma~\textup{\ref{l:branch}} let $Y(X)$ be the branch of the algebraic function defined by $P_N(X,Y)=0$ through the point $(x,Y_0)$, and let $Y'$, $Y''$ be its derivatives at $x$. Then $Y'>0$, and
\begin{equation}\label{eq:modleg}
\gamma=Y',\qquad M=\sqrt{N\,Y'\,\frac{x(1-x)}{Y_0(1-Y_0)}},\qquad \nu=\frac12\Bigl(\frac{Y''}{Y'}+\frac{1-2x}{x(1-x)}-Y'\,\frac{1-2Y_0}{Y_0(1-Y_0)}\Bigr)
\end{equation}
is a leg from $x$ to $Y_0$, of positive multiplier.
\end{lemma}
\begin{proof}
By Lemma~\ref{l:branch} and by continuity, $Y(\sff(\ii T'))=\sff(\ii T'/N)$ for $T'$ near $T$. Let $\mathsf M(X)=F(Y(X))/F(X)$, a positive real-analytic function near $x$. Dividing \eqref{eq:dq} at $\ii T'/N$, where the nome is $q^{1/N}$, by \eqref{eq:dq} at $\ii T'$ gives $\mathsf M^2=N\,Y'\,X(1-X)/(Y(1-Y))$; in particular $Y'>0$. The logarithmic derivative of this formula is $2\mathsf M'/\mathsf M$, which is twice the number $\nu$ of \eqref{eq:modleg} at $X=x$. Lemma~\ref{l:legfam} with the parameter $X$, $\varphi(X)=X$, $\psi=Y$ and $\mu=\mathsf M$ gives the claim.
\end{proof}

Thus a modular leg is determined by the first two derivatives of the branch at $x$, which are rational functions of $x$, $Y_0$ and the partial derivatives of $P_N$ of order at most two. The formula for $\mathsf M^2$ is the analogue of \eqref{eq:multformula}.

\begin{remark}[The points on the imaginary axis]\label{r:tau}
If $x=\sff(\ii T)$, then $F(1-x)/F(x)=\sqrt\ell\,T$ by \eqref{eq:inv}, and $1-x=\sff(\ii/(\ell T))$ by \eqref{eq:fricke}. Suppose that $y=\sff(\ii T/N_1)$ and $1-y=\sff(\ii T/N_2)$. Then $T^2=N_1N_2/\ell$, and the multipliers $M_1=F(y)/F(x)$ and $M_2=F(1-y)/F(x)$ satisfy $M_2/M_1=F(1-y)/F(y)=\sqrt{N_2/N_1}$. This relation is visible in Table~\ref{tab:params} at the points with two explicit legs and is a useful check, but it is not used in the proofs.
\end{remark}

\subsection{Computation of the modular equations}\label{ss:compute}
The eight polynomials $\Phi_N$ are computed from $q$-expansions by integer arithmetic, as follows. Let $e=24/(\ell-1)$ and $\mathsf g=q\,\sU=\prod_{\ell\nmid j}(1-q^j)^{e}$. For $1\le i\le N$ the sum of the $i$-th powers of the $N$ roots $\sU((\tau+j)/N)$ is $N\sum_{l\ge-1}[q^{Nl+i}]\,\mathsf g^i\cdot q^{l}$, by the orthogonality of the $N$-th roots of unity; Newton's identities give the elementary symmetric functions $E_k$ of these roots modulo $q^{N+1}$, and the coefficient of $V^{N+1-k}$ in \eqref{eq:Phip} is $(-1)^k(E_k+\sU(N\tau)E_{k-1})$ with $\sU(N\tau)=q^{-N}-e+O(q^N)$. Its terms of nonpositive degree in $q$ determine a polynomial in $\sU$ of degree at most $N+1$, by subtracting successively multiples of $\sU^{N+1},\dots,\sU^0$, and by Section~\ref{ss:Phi} this polynomial is the coefficient. The eight polynomials were computed in this way and, independently, from the traces of powers by means of the Faber polynomials of $\sU$; the two results agree. They are symmetric in $U$ and $V$; their largest coefficients have between $12$ digits, for $(\ell,N)=(3,5)$, and $67$ digits, for $(2,17)$.

\section{The transfer principle}\label{s:transfer}
The third step combines the coordinates of a series with legs. Throughout this section $(a,w)$ is a point of\/ $\cW$, the numbers $x$, $y$ and the periods $\Pi_0,\Pi_1,\Pi_2$ are those of Lemmas~\ref{l:brafman} and~\ref{l:periods}, and
\begin{equation}\label{eq:pq}
\fp=F(x)^2,\qquad \fq=F(x)F'(x).
\end{equation}

\begin{proposition}[Two reductions]\label{p:transfer}
Let $S=h\,\Pi_0+X\,\Pi_1+Y\,\Pi_2$.
\begin{enumerate}
\item[(a)] If $(\gamma,\nu,M)$ is a leg from $x$ to $y$, then
\begin{equation}\label{eq:reda}
\begin{gathered}
\Pi_0=M\fp,\qquad \Pi_1=M\fq,\qquad \Pi_2=\frac M\gamma\,(\nu\fp+\fq),\\
S=M\,(\cA\,\fp+\cB\,\fq),\qquad \cA=h+\frac{Y\nu}{\gamma},\quad \cB=X+\frac{Y}{\gamma}.
\end{gathered}
\end{equation}
\item[(b)] If $y\notin(-\infty,0]$ and $(\gamma,\nu,M)$ is a leg from $x$ to $1-y$, then
\begin{equation}\label{eq:redb}
\begin{gathered}
\Pi_2=\frac{\sin\pi s}{\pi\,M\,y(1-y)}-\frac{\nu\,\Pi_0+\Pi_1}{\gamma},\\
S=\cA\,\Pi_0+\cB\,\Pi_1+\frac{Y\,\sin\pi s}{\pi\,M\,y(1-y)},\qquad \cA=h-\frac{Y\nu}{\gamma},\quad \cB=X-\frac{Y}{\gamma}.
\end{gathered}
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
(a) By \eqref{eq:leg}, $F(y)=MF(x)$ and $F'(y)=\frac M\gamma(\nu F(x)+F'(x))$; multiply by $F(x)$ or $F'(x)$.

(b) By Lemma~\ref{l:wronskian} at $u=y$ and \eqref{eq:nozero},
\[
\Pi_2=F(x)F'(y)=\frac{F(x)}{F(1-y)}\Bigl(\frac{\sin\pi s}{\pi\,y(1-y)}-F(y)F'(1-y)\Bigr),
\]
and \eqref{eq:leg} gives $F(1-y)=MF(x)$ and $F(y)F'(1-y)/M=(\nu\,\Pi_0+\Pi_1)/\gamma$.
\end{proof}

The pair $(\cA,\cB)$ is called the \emph{reduced pair} of the series with respect to the leg. In case~(a) the series depends on the two unknown numbers $\fp$ and $\fq$; in case~(b) it depends on the two unknown numbers $\Pi_0$ and $\Pi_1$ and on $1/\pi$. In both cases one further relation suffices to evaluate it. The relation is another series at the same point whose value is known, or a second leg.

\begin{corollary}[Four rules]\label{c:rules}
Let $S$ and $S_0$ be two series at the same point, with coordinates $(h,X,Y)$ and $(h_0,X_0,Y_0)$.
\begin{enumerate}
\item[\textup{(R1)}] Let $(\gamma,\nu,M)$ be a leg from $x$ to $y$, and let $(\cA,\cB)$, $(\cA_0,\cB_0)$ be the reduced pairs \eqref{eq:reda}. If $(\cA,\cB)=\kappa\,(\cA_0,\cB_0)$, then $S=\kappa\,S_0$.
\item[\textup{(R2)}] Let $y\notin(-\infty,0]$, let $(\gamma,\nu,M)$ be a leg from $x$ to $1-y$, and let $(\cA,\cB)$, $(\cA_0,\cB_0)$ be the reduced pairs \eqref{eq:redb}. If $(\cA,\cB)=\kappa\,(\cA_0,\cB_0)$, then
\begin{equation}\label{eq:R2}
S=\kappa\,S_0+\frac{(Y-\kappa Y_0)\,\sin\pi s}{\pi\,M\,y(1-y)} .
\end{equation}
\item[\textup{(R3)}] Let $0<y<1$, let $(\gamma_1,\nu_1,M_1)$ be a leg from $x$ to $y$ and $(\gamma_2,\nu_2,M_2)$ a leg from $x$ to $1-y$, and let $(\cA,\cB)$ be the reduced pair \eqref{eq:reda} with respect to the first leg. If
\begin{equation}\label{eq:R3c}
(\cA,\cB)=k\,\Bigl(\frac{\nu_1}{\gamma_1}+\frac{\nu_2}{\gamma_2},\ \frac1{\gamma_1}+\frac1{\gamma_2}\Bigr),
\qquad\text{then}\qquad S=\frac{k\,\sin\pi s}{\pi\,y(1-y)\,M_2}.
\end{equation}
If $y=\frac12$, the two legs may be taken equal: for a leg $(\gamma,\nu,M)$ from $x$ to $\frac12$, the condition is $\cA=\nu\,\cB$ and the value is $S=2\gamma\,\cB\,\sin(\pi s)/(\pi M)$.
\item[\textup{(R4)}] Let $0<x<1$, let $(\gamma_1,\nu_1,M_1)$ be a leg from $x$ to $y$ and $(\gamma_2,\nu_2,M_2)$ a leg from $x$ to $1-x$, and let $(\cA,\cB)$ be the reduced pair \eqref{eq:reda} with respect to the first leg. If
\begin{equation}\label{eq:R4c}
(\cA,\cB)=k\,\Bigl(\frac{\nu_2}{\gamma_2},\ 1+\frac1{\gamma_2}\Bigr),
\qquad\text{then}\qquad S=\frac{k\,M_1\,\sin\pi s}{\pi\,x(1-x)\,M_2}.
\end{equation}
\end{enumerate}
\end{corollary}
\begin{proof}
(R1) and (R2) follow at once from \eqref{eq:reda} and \eqref{eq:redb}. For (R3), insert $F(y)=M_1F(x)$, $F(1-y)=M_2F(x)$ and the two expressions \eqref{eq:leg} for $F'(y)$ and $F'(1-y)$ into the Wronskian \eqref{eq:wr} at $u=y$:
\begin{equation}\label{eq:wry}
M_1M_2\Bigl(\Bigl(\frac{\nu_1}{\gamma_1}+\frac{\nu_2}{\gamma_2}\Bigr)\fp+\Bigl(\frac1{\gamma_1}+\frac1{\gamma_2}\Bigr)\fq\Bigr)=\frac{\sin\pi s}{\pi\,y(1-y)} .
\end{equation}
By \eqref{eq:reda} and \eqref{eq:R3c}, $S=M_1(\cA\fp+\cB\fq)$ is $k/M_2$ times the right-hand side. If $y=\frac12$ and the two legs are equal, then $k=\gamma\cB/2$ and $y(1-y)=\frac14$. For (R4), the Wronskian at $u=x$ and the second leg give
\begin{equation}\label{eq:wrx}
M_2\Bigl(\frac{\nu_2}{\gamma_2}\,\fp+\Bigl(1+\frac1{\gamma_2}\Bigr)\fq\Bigr)=\frac{\sin\pi s}{\pi\,x(1-x)},
\end{equation}
and $S=M_1(\cA\fp+\cB\fq)$ is $kM_1/M_2$ times the right-hand side.
\end{proof}

Each rule requires that two vectors of $\C^2$ be proportional, which is one algebraic condition on the weight. For a linear weight $dn+e$ the coordinates are $(e,\,d\,Dx,\,d\,Dy)$, so that at a point with two legs there is, up to a factor, exactly one linear weight for which \eqref{eq:R3c} or \eqref{eq:R4c} holds; in this sense the points and the legs determine the series. In (R2) the two terms of \eqref{eq:R2} are algebraic multiples of $1/\pi$ when $S_0$ is, and their sum can be much smaller than each of them (Section~\ref{ss:I1}).

\section{The points, three examples and the proofs}\label{s:proofs}
The fourth step is a finite computation. This section lists its data, carries it out by hand in three cases, one for each of the rules (R3), (R4) and (R2), and states precisely what is verified by the program in the remaining cases.

\subsection{The points}\label{ss:points}
For a series with parameters $(b,c,m)$ of the type with signature $s$ we put, in accordance with \eqref{eq:aw} and \eqref{eq:xy},
\begin{equation}\label{eq:point}
a=\frac{C_sb}{m},\quad\ w=\frac{4C_s^2c}{m^2},\quad\ t=\frac{C_s}{m}\sqrt{b^2-4c},\quad\ \rho=\sqrt{1-2a+t^2},\quad\ x,\ y=\frac{1-\rho\mp t}{2},
\end{equation}
where $\sqrt{b^2-4c}=\ii\sqrt{4c-b^2}$ if $b^2<4c$. Table~\ref{tab:points} lists $a$, $t$ and $\rho$ for the thirty points of Theorems~\ref{t:A}--\ref{t:D} and for four further points that occur in Section~\ref{s:remarks}. In all cases $\varrho(a,w)<1$ and $t\ne0$, so that $(a,w)\in\cW$; the number $\rho^2$ is rational and positive, and $t$ and $\rho$ are rational multiples of square roots of integers. The numbers $x$ and $y$ are real except at the points I1, II10, II11, II12 and III5, where $b^2<4c$. The pairs of points (I3,\,I4), (II2,\,II5), (II3,\,A1), (II4,\,A2), (II6,\,II8), (II7,\,II9), (III1,\,III4), (III6,\,III7), (III8,\,III9), (III10,\,III11) and (III12,\,III13) are exchanged by the reflection $y\mapsto1-y$ of Section~\ref{ss:brafman}; the two points of a pair have the same $x$, and the columns $t$ and $\rho$ are exchanged.

\begin{table}[p]
\centering
\caption{The points and their proofs. The columns $a$, $t$, $\rho$ are defined in \eqref{eq:point}. The last three columns give the rule of Corollary~\ref{c:rules} and the legs: families of Table~\ref{tab:families}, or modular legs $\Phi_N$ (Lemma~\ref{l:modleg}). For (R1) and (R2) the base series is the series of \cite{CWZ13} at the same point (Table~\ref{tab:bases}). The points II8, II9, A1, A2 belong to Section~\ref{s:remarks}.}\label{tab:points}
\smallskip
\scriptsize\setlength{\tabcolsep}{3.2pt}\renewcommand{\arraystretch}{1.5}
\begin{tabular}{@{}lccccclcc@{}}
\toprule
point&$(b,c)$&$m$&$a$&$t$&$\rho$&rule&leg $x\to y$&leg $x\to1-y$\\
\midrule
I1&$(1,16)$&$-256$&$-\frac{1}{16}$&$-\frac{3\sqrt{7}\,\ii}{16}$&$\frac{15}{16}$&(R2), base (I1)&&$\mathrm{L}$\\
I2&$(34,1)$&$-1024$&$-\frac{17}{32}$&$-\frac{3\sqrt{2}}{8}$&$\frac{5\sqrt{6}}{8}$&(R1), base (I2)&$\mathrm{C}_2$&\\
I3&$(194,1)$&$4096$&$\frac{97}{128}$&$\frac{7\sqrt{3}}{16}$&$\frac{\sqrt{15}}{16}$&(R2), base (I3)&&$\mathrm{C}_2$\\
I4&$(62,1)$&$4096$&$\frac{31}{128}$&$\frac{\sqrt{15}}{16}$&$\frac{7\sqrt{3}}{16}$&(R1), base (I4)&$\mathrm{C}_2$&\\
I5&$(8,-2)$&$256$&$\frac{1}{2}$&$\frac{3\sqrt{2}}{8}$&$\frac{3\sqrt{2}}{8}$&(R3), $y=\frac12$&$\mathrm{L}^{\!*}$&\\
\addlinespace[2pt]
II1&$(18,6)$&$972$&$\frac{1}{2}$&$\frac{5\sqrt{3}}{18}$&$\frac{5\sqrt{3}}{18}$&(R3), $y=\frac12$&$\mathrm{Q}_3$&\\
II2&$(10,1)$&$10^3$&$\frac{27}{100}$&$\frac{27\sqrt{6}}{250}$&$\frac{91}{125}$&(R3)&$\mathrm{Q}_3$&$\mathrm{C}_3$\\
II3&$(198,1)$&$18^3$&$\frac{11}{12}$&$\frac{35\sqrt{2}}{54}$&$\frac{\sqrt{5}}{27}$&(R3)&$\Phi_{5}$&$\mathrm{Q}_3$\\
II4&$(970,1)$&$30^3$&$\frac{97}{100}$&$\frac{99\sqrt{6}}{250}$&$\frac{\sqrt{14}}{125}$&(R3)&$\Phi_{7}$&$\mathrm{Q}_3$\\
II5&$(730,729)$&$30^3$&$\frac{73}{100}$&$\frac{91}{125}$&$\frac{27\sqrt{6}}{250}$&(R3)&$\mathrm{C}_3$&$\mathrm{Q}_3$\\
II6&$(102,1)$&$102^3$&$\frac{3}{1156}$&$\frac{5\sqrt{26}}{9826}$&$\frac{3465\sqrt{2}}{4913}$&(R3)&$\mathrm{Q}_3$&$\Phi_{13}$\\
II7&$(198,1)$&$198^3$&$\frac{1}{1452}$&$\frac{35\sqrt{2}}{71874}$&$\frac{8710\sqrt{17}}{35937}$&(R3)&$\mathrm{Q}_3$&$\Phi_{17}$\\
II8&$(39202,1)$&$102^3$&$\frac{1153}{1156}$&$\frac{3465\sqrt{2}}{4913}$&$\frac{5\sqrt{26}}{9826}$&(R3)&$\Phi_{13}$&$\mathrm{Q}_3$\\
II9&$(287298,1)$&$198^3$&$\frac{1451}{1452}$&$\frac{8710\sqrt{17}}{35937}$&$\frac{35\sqrt{2}}{71874}$&(R3)&$\Phi_{17}$&$\mathrm{Q}_3$\\
II10&$(26,729)$&$24^3$&$\frac{13}{256}$&$\frac{\sqrt{35}\,\ii}{64}$&$\frac{27\sqrt{5}}{64}$&(R2), base (II10)&&$\mathrm{C}_3$\\
II11&$(70,3645)$&$-5400$&$-\frac{7}{20}$&$-\frac{11\sqrt{5}\,\ii}{50}$&$\frac{27\sqrt{5}}{50}$&(R2), base (II11)&&$\mathrm{Q}_3$\\
II12&$(40,1458)$&$-13500$&$-\frac{2}{25}$&$-\frac{23\sqrt{2}\,\ii}{250}$&$\frac{189\sqrt{2}}{250}$&(R2), base (II12)&&$\mathrm{C}_3$\\
II13&$(15,-5)$&$-675$&$-\frac{3}{5}$&$-\frac{7\sqrt{5}}{25}$&$\frac{18\sqrt{5}}{25}$&(R4)&$\mathrm{Q}_3$&$\Phi_{5}\colon x\to1-x$\\
II14&$(18,-3)$&$-1944$&$-\frac{1}{4}$&$-\frac{\sqrt{21}}{18}$&$\frac{13\sqrt{3}}{18}$&(R4)&$\mathrm{Q}_3$&$\Phi_{7}\colon x\to1-x$\\
A1&$(18,1)$&$18^3$&$\frac{1}{12}$&$\frac{\sqrt{5}}{27}$&$\frac{35\sqrt{2}}{54}$&(R3)&$\mathrm{Q}_3$&$\Phi_{5}$\\
A2&$(30,1)$&$30^3$&$\frac{3}{100}$&$\frac{\sqrt{14}}{125}$&$\frac{99\sqrt{6}}{250}$&(R3)&$\mathrm{Q}_3$&$\Phi_{7}$\\
\addlinespace[2pt]
III1&$(52,1)$&$66^2$&$\frac{832}{1089}$&$\frac{160\sqrt{3}}{363}$&$\frac{85}{363}$&(R3)&$\mathrm{C}_4$&$\mathrm{Q}_4$\\
III2&$(110,1)$&$-96^2$&$-\frac{55}{72}$&$-\frac{\sqrt{21}}{6}$&$\frac{2\sqrt{7}}{3}$&(R1), base (III2)&$\mathrm{C}_4$&\\
III3&$(98,1)$&$112^2$&$\frac{1}{2}$&$\frac{10\sqrt{6}}{49}$&$\frac{10\sqrt{6}}{49}$&(R3), $y=\frac12$&$\mathrm{C}_4$&\\
III4&$(257,256)$&$264^2$&$\frac{257}{1089}$&$\frac{85}{363}$&$\frac{160\sqrt{3}}{363}$&(R3)&$\mathrm{Q}_4$&$\mathrm{C}_4$\\
III5&$(7,4096)$&$-168^2$&$-\frac{1}{63}$&$-\frac{11\sqrt{15}\,\ii}{147}$&$\frac{64\sqrt{5}}{147}$&(R2), base (III5)&&$\mathrm{Q}_4$\\
III6&$(322,1)$&$336^2$&$\frac{23}{126}$&$\frac{4\sqrt{5}}{49}$&$\frac{38\sqrt{10}}{147}$&(R3)&$\mathrm{C}_4$&$\Phi_{5}$\\
III7&$(1442,1)$&$336^2$&$\frac{103}{126}$&$\frac{38\sqrt{10}}{147}$&$\frac{4\sqrt{5}}{49}$&(R3)&$\Phi_{5}$&$\mathrm{C}_4$\\
III8&$(898,1)$&$912^2$&$\frac{449}{6498}$&$\frac{20\sqrt{14}}{1083}$&$\frac{220\sqrt{21}}{1083}$&(R3)&$\mathrm{C}_4$&$\Phi_{7}$\\
III9&$(12098,1)$&$912^2$&$\frac{6049}{6498}$&$\frac{220\sqrt{21}}{1083}$&$\frac{20\sqrt{14}}{1083}$&(R3)&$\Phi_{7}$&$\mathrm{C}_4$\\
III10&$(10402,1)$&$10416^2$&$\frac{743}{121086}$&$\frac{170\sqrt{26}}{141267}$&$\frac{12980\sqrt{13}}{47089}$&(R3)&$\mathrm{C}_4$&$\Phi_{13}$\\
III11&$(1684802,1)$&$10416^2$&$\frac{120343}{121086}$&$\frac{12980\sqrt{13}}{47089}$&$\frac{170\sqrt{26}}{141267}$&(R3)&$\Phi_{13}$&$\mathrm{C}_4$\\
III12&$(39202,1)$&$39216^2$&$\frac{19601}{12014802}$&$\frac{770\sqrt{2}}{667489}$&$\frac{342860\sqrt{34}}{2002467}$&(R3)&$\mathrm{C}_4$&$\Phi_{17}$\\
III13&$(23990402,1)$&$39216^2$&$\frac{11995201}{12014802}$&$\frac{342860\sqrt{34}}{2002467}$&$\frac{770\sqrt{2}}{667489}$&(R3)&$\Phi_{17}$&$\mathrm{C}_4$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The explicit legs}\label{ss:params}
Table~\ref{tab:params} gives the parameters of the legs that come from the seven families. A parameter is shared by the points of a reflection pair: the leg that ends at $y$ for one of them ends at $1-y$ for the other.

\begin{table}[ht]
\centering
\caption{Parameters and multipliers of the explicit legs. For $(\Qfour)$ and $(\Cfour)$ the multiplier is the square root of $M^2$ with positive real part.}\label{tab:params}
\smallskip
\footnotesize\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.36}
\begin{tabular}{@{}llll@{}}
\toprule
family&points&parameter&multiplier\\
\midrule
$(\mathrm{L}^{\!*})$&I5&$h=\frac{\sqrt{2}}{2}$&$M=\sqrt[4]{2}$\\
\addlinespace[2pt]
$(\mathrm{L})$&I1&$h=\frac{3-\sqrt{7}\,\ii}{8}$&$M=\frac{11+\sqrt{7}\,\ii}{8}$\\
\addlinespace[2pt]
$(\mathrm{C}_2)$&I2&$p=\frac{-2+3\sqrt{2}-\sqrt{6}}{4}$&$M=\frac{3\sqrt{2}-\sqrt{6}}{2}$\\
&I3, I4&$p=\frac{-2-\sqrt{3}+\sqrt{15}}{4}$&$M=\frac{-\sqrt{3}+\sqrt{15}}{2}$\\
\addlinespace[2pt]
$(\mathrm{Q}_3)$&II1&$k=\frac{-3+2\sqrt{3}}{3}$&$M=\frac{2\sqrt{3}}{3}$\\
&II2, II5&$k=\frac{-7+3\sqrt{6}}{5}$&$M=\frac{-2+3\sqrt{6}}{5}$\\
&II3, A1&$k=\frac{-3-\sqrt{2}+2\sqrt{5}}{3}$&$M=\frac{-\sqrt{2}+2\sqrt{5}}{3}$\\
&II4, A2&$k=\frac{-5-\sqrt{6}+2\sqrt{14}}{5}$&$M=\frac{-\sqrt{6}+2\sqrt{14}}{5}$\\
&II6, II8&$k=\frac{-17-6\sqrt{2}+5\sqrt{26}}{17}$&$M=\frac{-6\sqrt{2}+5\sqrt{26}}{17}$\\
&II7, II9&$k=\frac{-33+35\sqrt{2}-4\sqrt{17}}{33}$&$M=\frac{35\sqrt{2}-4\sqrt{17}}{33}$\\
&II11&$k=\frac{-5+3\sqrt{5}+\sqrt{5}\,\ii}{5}$&$M=\frac{3\sqrt{5}+\sqrt{5}\,\ii}{5}$\\
&II13&$k=\frac{-5+2\sqrt{5}}{5}$&$M=\frac{2\sqrt{5}}{5}$\\
&II14&$k=\frac{-3-\sqrt{3}+\sqrt{21}}{3}$&$M=\frac{-\sqrt{3}+\sqrt{21}}{3}$\\
\addlinespace[2pt]
$(\mathrm{C}_3)$&II2, II5&$p=\frac{4-\sqrt{6}}{10}$&$M=\frac{9-\sqrt{6}}{5}$\\
&II10&$p=\frac{-1+3\sqrt{5}-3\sqrt{7}\,\ii+\sqrt{35}\,\ii}{16}$&$M=\frac{7+3\sqrt{5}-3\sqrt{7}\,\ii+\sqrt{35}\,\ii}{8}$\\
&II12&$p=\frac{-1+3\sqrt{2}-3\ii+4\sqrt{2}\,\ii}{10}$&$M=\frac{4+3\sqrt{2}-3\ii+4\sqrt{2}\,\ii}{5}$\\
\addlinespace[2pt]
$(\mathrm{Q}_4)$&III1, III4&$v=\frac{2-\sqrt{3}}{4}$&$M^2=\frac{26-8\sqrt{3}}{11}$\\
&III5&$v=\frac{1+16\sqrt{3}\,\ii-7\sqrt{15}\,\ii}{2}$&$M^2=\frac{-1+12\sqrt{5}+4\sqrt{3}\,\ii+\sqrt{15}\,\ii}{14}$\\
\addlinespace[2pt]
$(\mathrm{C}_4)$&III1, III4&$r=\frac{-5+3\sqrt{3}}{2}$&$M^2=\frac{39-12\sqrt{3}}{11}$\\
&III2&$r=14+9\sqrt{3}-6\sqrt{7}-3\sqrt{21}$&$M^2=6-3\sqrt{3}$\\
&III3&$r=-22+9\sqrt{6}$&$M^2=\frac{9}{7}$\\
&III6, III7&$r=-40-27\sqrt{2}+18\sqrt{5}+12\sqrt{10}$&$M^2=\frac{33-18\sqrt{2}}{7}$\\
&III8, III9&$r=-112-45\sqrt{6}+30\sqrt{14}+24\sqrt{21}$&$M^2=\frac{93-30\sqrt{6}}{19}$\\
&III10, III11&$r=-1300-918\sqrt{2}+360\sqrt{13}+255\sqrt{26}$&$M^2=\frac{1083-612\sqrt{2}}{217}$\\
&III12, III13&$r=-4900+3465\sqrt{2}-1188\sqrt{17}+840\sqrt{34}$&$M^2=\frac{4083-792\sqrt{17}}{817}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[The explicit legs]\label{l:explicit}
For every entry of Table~\textup{\ref{tab:params}} and every point named in it, the parameter $k_0$ satisfies $\varphi(k_0)=x$ and $\psi(k_0)=y$, respectively $\psi(k_0)=1-y$, as indicated in Table~\textup{\ref{tab:points}}; it lies in the interval $I$ of Table~\textup{\ref{tab:families}} if it is real, and it or its complex conjugate satisfies the hypotheses of Lemma~\textup{\ref{l:complex}} otherwise; and $\varphi'(k_0)\psi'(k_0)\ne0$. Consequently
\begin{equation}\label{eq:expleg}
(\gamma,\nu,M)=\Bigl(\frac{\psi'}{\varphi'},\ \frac{(\mu^2)'}{2\mu^2\,\varphi'},\ \mu\Bigr)(k_0)
\end{equation}
is a leg from $x$ to $y$, respectively to $1-y$, and $M^2=N\gamma\,x(1-x)/(\psi(k_0)(1-\psi(k_0)))$.
\end{lemma}
\begin{proof}
The equalities and inequalities are verified by the program in exact arithmetic; the parameters were found as the common root of the two polynomials $\varphi(k)-x$ and $\psi(k)-y$ over the field $\Q(t,\rho)$. For the five non-real parameters the hypotheses of Lemma~\ref{l:complex} read as follows. For I1, $\Rea h_0=\frac38>0$. For III5, $|v_0|^2=376-168\sqrt5<1$. For II12, $p_0$ has real part $(3\sqrt2-1)/10$, imaginary part $(4\sqrt2-3)/10$ and $|p_0|^2=(6-3\sqrt2)/10$; these satisfy \eqref{eq:condC3}, the last condition being equivalent to $|p_0|^2+\Rea p_0=\frac12$. For II10 the same holds for $\conj{p_0}$, with real part $(3\sqrt5-1)/16$, imaginary part $(3\sqrt7-\sqrt{35})/16$ and $|p_0|^2=(9-3\sqrt5)/16$. For II11, $k_0=-1+(3+\ii)/\sqrt5$ has $|k_0|^2=3-6/\sqrt5$, and $\Ima\psi(k_0)=\Ima(1-y)=11\sqrt5/100$; these satisfy \eqref{eq:condQ3}. The rest follows from Lemmas~\ref{l:legfam}, \ref{l:families} and~\ref{l:complex}; the last formula is \eqref{eq:multformula}.
\end{proof}

\subsection{First example: the point I5 and the rule (R3)}\label{ss:I5}
Here $(b,c,m)=(8,-2,256)$ and $s=\frac12$, so $a=\frac12$, $w=-\frac1{32}$, $t=\rho=\frac{3\sqrt2}8$, and
\[
x=\frac{4-3\sqrt2}{8},\qquad y=\frac12,\qquad Dx=-\frac{\sqrt2}{24},\quad Dy=\frac{\sqrt2}{3},\quad Lx=0,\quad Ly=\frac{2\sqrt2}{3}
\]
by \eqref{eq:Dxy}. The family $(\Ls)$ at $h=\frac{\sqrt2}{2}$ has $\varphi=-(1-h)^2/(4h)=x$ and $\psi=1-h^2=\frac12$; since $\varphi'=(1-h^2)/(4h^2)=\frac14$, $\psi'=-2h=-\sqrt2$ and $\mu'/\mu=-1/(2h)$, the leg \eqref{eq:expleg} from $x$ to $y$ is
\[
(\gamma,\nu,M)=\bigl(-4\sqrt2,\ -2\sqrt2,\ \sqrt[4]{2}\,\bigr).
\]
For the three weights of the point, \eqref{eq:hjlvalues}, \eqref{eq:form} and \eqref{eq:reda} give
\[
\renewcommand{\arraystretch}{1.25}
\begin{array}{lcccc}
&(h,j,l)&(X,Y)&\cA&\cB\\[1pt]
\text{(I5)}&(1,\,6,\,0)&\bigl(-\frac{\sqrt2}{4},\ 2\sqrt2\bigr)&1+\sqrt2&-\frac12-\frac{\sqrt2}{4}\\
\text{(I5$'$)}&(1,\,6,\,-4)&\bigl(-\frac{\sqrt2}{4},\ -\frac{2\sqrt2}{3}\bigr)&1-\frac{\sqrt2}{3}&\frac16-\frac{\sqrt2}{4}\\
\text{(I5$''$)}&\bigl(0,\,0,\,-\frac9{16}\bigr)&\bigl(0,\ -\frac{3\sqrt2}{8}\bigr)&-\frac{3\sqrt2}{16}&\frac3{32}
\end{array}
\]
In each row $\cA=\nu\,\cB$, which is the condition of (R3) for $y=\frac12$, and the value $2\gamma\cB/(\pi M)$ of the series is
\[
\frac{4+4\sqrt2}{\sqrt[4]{2}\,\pi},\qquad \frac{4\,(3-\sqrt2)}{3\sqrt[4]{2}\,\pi},\qquad -\frac{3\sqrt[4]{2}}{4\,\pi} .
\]
These are the constants of Table~\ref{tab:I}, because $\sqrt{8+6\sqrt2}=\sqrt[4]{2}\,(2+\sqrt2)$. This proves (I5), (I5$'$) and (I5$''$); no evaluation of $F$ is used, only the relation $F(\frac12)F'(\frac12)=2/\pi$, which is \eqref{eq:wr} at $u=\frac12$.

\subsection{Second example: the point II13 and the rule (R4)}\label{ss:II13}
Here $(b,c,m)=(15,-5,-675)$ and $s=\frac13$, so $a=-\frac35$, $t=-\frac{7\sqrt5}{25}$, $\rho=\frac{18\sqrt5}{25}$, and
\begin{gather*}
x=\frac{25-11\sqrt5}{50},\qquad y=\frac{1-\sqrt5}{2},\qquad x(1-x)=\frac1{125},\\
Dx=\frac{\sqrt5}{450},\qquad Dy=-\frac{5\sqrt5}{18},\qquad Lx=\frac{\sqrt5}{126},\qquad Ly=\frac{55\sqrt5}{126}.
\end{gather*}
The point $y$ is negative, and the first leg, from $x$ to $y$, is given by $(\Qthree)$ at $k_0=-1+\frac{2}{\sqrt5}$, which is negative: $(\gamma_1,\nu_1,M_1)=(-50,\ -\frac{10\sqrt5}{3},\ \frac{2}{\sqrt5})$. The second leg joins $x$ to $1-x$ and has degree~$5$: with $\ell=3$ one has $x=\sff(\ii T)$ and $1-x=\sff(\ii T/5)$ for $T=\sqrt{5/3}$, the pair $(x,1-x)$ is a simple point of the curve $P_5=0$, and Lemma~\ref{l:modleg} gives
\[
(\gamma_2,\nu_2,M_2)=\Bigl(1,\ \frac{20\sqrt5}{3},\ \sqrt5\Bigr).
\]
The values $\gamma_2=1$ and $M_2=\sqrt3\,T$ are as they must be: the curve is invariant under $(X,Y)\mapsto(1-Y,1-X)$, which fixes the point, and Remark~\ref{r:tau} applies. The vector of \eqref{eq:R4c} is $(\nu_2/\gamma_2,\ 1+1/\gamma_2)=(\frac{20\sqrt5}{3},\,2)$. For the weight $9n+2$ the coordinates are $(h,X,Y)=(2,\ \frac{\sqrt5}{50},\ -\frac{5\sqrt5}{2})$, so that
\[
\cA=2+\frac{Y\nu_1}{\gamma_1}=\frac76,\qquad \cB=X+\frac{Y}{\gamma_1}=\frac{7\sqrt5}{100},\qquad (\cA,\cB)=\frac{7\sqrt5}{200}\,\Bigl(\frac{20\sqrt5}{3},\ 2\Bigr),
\]
and (R4) gives the value
\[
\frac{k\,M_1\sin\frac\pi3}{\pi\,x(1-x)\,M_2}=\frac{7\sqrt5}{200}\cdot\frac25\cdot\frac{\sqrt3}{2}\cdot\frac{125}{\pi}=\frac{7\sqrt{15}}{8\pi},
\]
which is (II13). For the weight $(45n+31)\,n/(n+1)$ one has $(h,j,l)=(-14,-18,63)$, $(\cA,\cB)=(-\frac{19}{6},-\frac{19\sqrt5}{100})$, $k=-\frac{19\sqrt5}{200}$, and the value is $-19\sqrt{15}/(8\pi)$, which is (II13$'$).

\subsection{Third example: the point I1 and the rule (R2)}\label{ss:I1}
Here $(b,c,m)=(1,16,-256)$ and $s=\frac12$, so $a=-\frac1{16}$, $w=\frac14$, $t=-\frac{3\sqrt7}{16}\,\ii$, $\rho=\frac{15}{16}$, and
\[
x=\frac{1+3\sqrt7\,\ii}{32},\qquad Dx=\frac{47+45\sqrt7\,\ii}{480},\qquad Lx=\frac{119+5\sqrt7\,\ii}{210},
\]
and $y$, $Dy$, $Ly$ are the complex conjugates of $x$, $Dx$, $Lx$.
The leg from $x$ to $1-y$ is given by Landen's transformation $(\LL)$ at $h_0=\frac{3-\sqrt7\,\ii}{8}$, for which $h_0^2=y$; Lemma~\ref{l:complex}\,(a) applies because $\Rea h_0>0$, and
\[
(\gamma,\nu,M)=\Bigl(-\frac{87+91\sqrt7\,\ii}{256},\ \frac{13-7\sqrt7\,\ii}{32},\ \frac{11+\sqrt7\,\ii}{8}\Bigr),\qquad M\,y(1-y)=\frac{13-7\sqrt7\,\ii}{64}.
\]
The base series is (I1), with the weight $30n+7$ and the value $24/\pi$ \cite{CWZ13}; its coordinates are $(7,\,30\,Dx,\,30\,Dy)$ and its reduced pair \eqref{eq:redb} is $(\cA_0,\cB_0)=(\frac{3+\sqrt7\,\ii}{2},\ \frac{-49+13\sqrt7\,\ii}{16})$. For (I1$'$), $(h,j,l)=(-49,-146,196)$ and one finds
\[
(\cA,\cB)=-\frac{149}{3}\,(\cA_0,\cB_0),\qquad Y-\kappa Y_0=\frac{56}{3}\,\bigl(13-7\sqrt7\,\ii\bigr),
\]
so that \eqref{eq:R2} gives
\[
\pi S=-\frac{149}{3}\cdot24+\frac{56}{3}\cdot64=\frac{-3576+3584}{3}=\frac83 .
\]
For (I1$''$), $(h,j,l)=(-9,-36,\frac{63}{8})$, $\kappa=-3$, $Y-\kappa Y_0=\frac34(13-7\sqrt7\,\ii)$ and $\pi S=-72+48=-24$. The two terms of \eqref{eq:R2} nearly cancel in the first case; this is typical for the rule (R2).

\subsection{Proof of Theorems~\ref{t:A}--\ref{t:D}}\label{ss:proof}
The base series for the rules (R1) and (R2) are the following.

\begin{theorem}[Chan, Wan and Zudilin {\cite[Theorem~1 and Table~1]{CWZ13}}]\label{t:CWZ}
For each row of Table~\textup{\ref{tab:bases}} the series \eqref{eq:shape} of the corresponding type with the weight $d_0n+e_0$ has the sum $C_0/\pi$.
\end{theorem}

\begin{table}[ht]
\centering
\caption{The nine base series, from \cite[Table~1]{CWZ13}.}\label{tab:bases}
\smallskip
\footnotesize\setlength{\tabcolsep}{8pt}\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lcccc@{}}
\toprule
label&$d_0n+e_0$&$(b,c)$&$m$&$C_0$\\
\midrule
(I1)&$30n+7$&$(1,16)$&$-256$&$24$\\
(I2)&$30n+7$&$(34,1)$&$-1024$&$12$\\
(I3)&$30n-1$&$(194,1)$&$4096$&$80$\\
(I4)&$42n+5$&$(62,1)$&$4096$&$16\sqrt{3}$\\
(II10)&$45n+7$&$(26,729)$&$24^3$&$\frac{8\,(3\sqrt3+\sqrt{15})}{3}$\\
(II11)&$9n+2$&$(70,3645)$&$-5400$&$\frac{15\sqrt3+\sqrt{15}}{6}$\\
(II12)&$63n+11$&$(40,1458)$&$-13500$&$\frac{25\,(3\sqrt3+4\sqrt6)}{12}$\\
(III2)&$28n+5$&$(110,1)$&$-96^2$&$3\sqrt{6}$\\
(III5)&$80n+13$&$(7,4096)$&$-168^2$&$\frac{7\,(3\sqrt{42}+2\sqrt{210})}{8}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorems~\textup{\ref{t:A}}--\textup{\ref{t:D}}]
Fix one of the forty-four series of Tables~\ref{tab:I}--\ref{tab:D}, let $C$ be its constant and $(h,X,Y)$ its coordinates at its point (Lemmas~\ref{l:hjl} and~\ref{l:periods}), and let the rule and the legs be those of Table~\ref{tab:points}. The explicit legs exist by Lemma~\ref{l:explicit}. For a modular leg with end $Y_0\in\{y,\,1-y,\,1-x\}$ the program verifies that $0<x<Y_0<1$, that $P_N(x,Y_0)=0$ and that $\partial P_N/\partial Y\ne0$ at $(x,Y_0)$; since $x=\sff(\ii T)$ for some $T>0$ by Lemma~\ref{l:modfun}, the leg exists by Lemma~\ref{l:modleg}, and its slope, shift and squared multiplier are computed from the partial derivatives of $P_N$ of order at most two. All multipliers of real legs are positive. The verification then depends on the rule.

\emph{Rule} (R3), \emph{nineteen series of Theorems~\textup{\ref{t:A}}--\textup{\ref{t:C}} and the eight series of Theorem~\textup{\ref{t:D}}.} One has $0<y<1$. The program verifies the proportionality \eqref{eq:R3c} with the number $k$ of Table~\ref{tab:k}, and the two statements
\[
k^2\sin^2\pi s=C^2\,y^2(1-y)^2\,M_2^2,\qquad k\,C>0,
\]
which say that the value in \eqref{eq:R3c} is $C/\pi$. At the points I5, II1 and III3, where $y=\frac12$, the two legs coincide.

\emph{Rule} (R4), \emph{the four series at} II13 \emph{and} II14. One has $0<x<\frac12$ and $y<0$. The program verifies \eqref{eq:R4c} with the number $k$ of Table~\ref{tab:k}, and $k^2M_1^2\sin^2\pi s=C^2x^2(1-x)^2M_2^2$, $kC>0$.

\emph{Rule} (R1), \emph{the five series at} I2, I4 \emph{and} III2. Let $(\cA_0,\cB_0)$ be the reduced pair of the base series of Table~\ref{tab:bases} at the same point, whose coordinates are $(e_0,\,d_0Dx,\,d_0Dy)$. The program verifies that $(\cA,\cB)=\kappa\,(\cA_0,\cB_0)$ with the rational number $\kappa$ of Table~\ref{tab:kappa} and that $\kappa\,C_0=C$. By Theorem~\ref{t:CWZ} and (R1) the sum is $C/\pi$.

\emph{Rule} (R2), \emph{the eight series at} I1, I3, II10, II11, II12 \emph{and} III5. The number $y$ is not real, or $0<y<1$ at I3. The program verifies that $(\cA,\cB)=\kappa\,(\cA_0,\cB_0)$ with the number $\kappa$ of Table~\ref{tab:kappa}, and that
\[
(C-\kappa\,C_0)\;M\,y(1-y)=\Lambda\,\sin\pi s,\qquad \Lambda=Y-\kappa\,Y_0,
\]
where $M$ is the multiplier of Table~\ref{tab:params}; at III5, where only $M^2$ is rational in the parameter, it verifies that the number $M$ defined by this equation satisfies $M^2=\mu(v_0)^2$ and $\Rea M>0$, in accordance with Lemma~\ref{l:complex}\,(b). By Theorem~\ref{t:CWZ} and \eqref{eq:R2} the sum is $C/\pi$.

All quantities lie in the field generated over $\Q$ by $t$, $\rho$, the parameters, $\sin\pi s$ and the constants, which is of the form $\Q(\sqrt{d_1},\dots,\sqrt{d_r})$ with $r\le5$, where each $d_i$ is $-1$ or a prime; the identities are checked by exact arithmetic in this field and the inequalities by interval arithmetic.
\end{proof}

\begin{table}[!htb]
\centering
\caption{The numbers $k$ of the rules (R3) and (R4). The labels without a prime in the right column belong to Theorem~\ref{t:D}; the last six entries belong to Proposition~\ref{p:further}.}\label{tab:k}
\smallskip
\scriptsize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.45}
\begin{tabular}{@{}lc@{\qquad}lc@{}}
\toprule
series&$k$&series&$k$\\
\midrule
(I5)&$1+\sqrt{2}$&(III8$'$)&$\frac{917859\sqrt{14}+749435\sqrt{21}}{129960}$\\
(I5$'$)&$\frac{3-\sqrt{2}}{3}$&(III9$'$)&$\frac{72330605\sqrt{14}+59057198\sqrt{21}}{454860}$\\
(I5$''$)&$-\frac{3\sqrt{2}}{16}$&(III10$'$)&$\frac{4135534937\sqrt{13}+2924264634\sqrt{26}}{3390408}$\\
(II1$'$)&$\frac{21\sqrt{3}}{40}$&(III12$'$)&$\frac{1776990826652\sqrt{2}+430983582513\sqrt{34}}{24029604}$\\
(II2$'$)&$\frac{4059+1551\sqrt{6}}{1000}$&(III6)&$\frac{2066\sqrt{5}+1461\sqrt{10}}{98}$\\
(II3$'$)&$\frac{18497\sqrt{2}+11866\sqrt{5}}{360}$&(III7)&$\frac{1461\sqrt{5}+1033\sqrt{10}}{1176}$\\
(II4$'$)&$\frac{19519\sqrt{6}+12838\sqrt{14}}{250}$&(III8)&$\frac{124035\sqrt{14}+101275\sqrt{21}}{25992}$\\
(II5$'$)&$\frac{352782+153873\sqrt{6}}{2000}$&(III9)&$\frac{101275\sqrt{14}+82690\sqrt{21}}{4332}$\\
(II6$'$)&$\frac{16239665\sqrt{2}+4502334\sqrt{26}}{393040}$&(III10)&$\frac{162365113\sqrt{13}+114809466\sqrt{26}}{3390408}$\\
(II7$'$)&$\frac{362725226\sqrt{2}+124426435\sqrt{17}}{958320}$&(III11)&$\frac{229618932\sqrt{13}+162365113\sqrt{26}}{282534}$\\
(II13)&$\frac{7\sqrt{5}}{200}$&(III12)&$\frac{11969932084\sqrt{2}+2903134971\sqrt{34}}{2669956}$\\
(II13$'$)&$-\frac{19\sqrt{5}}{200}$&(III13)&$\frac{2903134971\sqrt{2}+704113652\sqrt{34}}{4004934}$\\
(II14)&$\frac{-49\sqrt{3}+19\sqrt{21}}{24}$&(II8$'$)&$\frac{528208002\sqrt{2}+146555115\sqrt{26}}{49130}$\\
(II14$'$)&$\frac{245\sqrt{3}-95\sqrt{21}}{48}$&(II9$'$)&$\frac{565966326065\sqrt{2}+194105020444\sqrt{17}}{958320}$\\
(III1$'$)&$\frac{16296+9184\sqrt{3}}{3267}$&(A1$'$)&$\frac{1105\sqrt{2}+689\sqrt{5}}{720}$\\
(III3$'$)&$\frac{77\sqrt{6}}{90}$&(A2$'$)&$\frac{25382\sqrt{6}+16539\sqrt{14}}{18000}$\\
(III4$'$)&$\frac{207296+122608\sqrt{3}}{1815}$&(III11$'$)&$\frac{6907869457284\sqrt{13}+4884601610381\sqrt{26}}{6121570}$\\
(III6$'$)&$\frac{26858\sqrt{5}+18993\sqrt{10}}{882}$&(III13$'$)&$\frac{3165567551602599\sqrt{2}+767762901717188\sqrt{34}}{46724230}$\\
(III7$'$)&$\frac{77433\sqrt{5}+54749\sqrt{10}}{1960}$&&\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[!htb]
\centering
\caption{The numbers $\kappa$ of the rules (R1) and (R2), and $\Lambda=Y-\kappa Y_0$. The number $\Lambda$ enters only in (R2); it is not needed for (I2$'$), (I2$''$), (I4$'$), (I4$''$) and (III2$'$).}\label{tab:kappa}
\smallskip
\scriptsize\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.45}
\begin{tabular}{@{}lcc@{}}
\toprule
series&$\kappa$&$\Lambda$\\
\midrule
(I1$'$)&$-\frac{149}{3}$&$\frac{728-392\sqrt{7}\,\ii}{3}$\\
(I1$''$)&$-3$&$\frac{39-21\sqrt{7}\,\ii}{4}$\\
(I2$'$)&$-\frac{5}{9}$&$\frac{231\sqrt{2}+133\sqrt{6}}{36}$\\
(I2$''$)&$-\frac{1}{2}$&$\frac{-33\sqrt{2}-19\sqrt{6}}{64}$\\
(I3$'$)&$\frac{13}{3}$&$\frac{-29\sqrt{3}-13\sqrt{15}}{12}$\\
(I3$''$)&$-\frac{1}{4}$&$\frac{203\sqrt{3}+91\sqrt{15}}{256}$\\
(I4$'$)&$\frac{7}{3}$&$\frac{-145\sqrt{3}-65\sqrt{15}}{12}$\\
(I4$''$)&$-\frac{1}{4}$&$\frac{-29\sqrt{3}-13\sqrt{15}}{256}$\\
(II10$'$)&$\frac{-1690-756\sqrt{5}}{5}$&$\frac{76545+49329\sqrt{5}+42525\sqrt{7}\,\ii+15309\sqrt{35}\,\ii}{160}$\\
(II11$'$)&$-157$&$\frac{243\sqrt{5}-1701\sqrt{5}\,\ii}{10}$\\
(II12$'$)&$\frac{-10508-7425\sqrt{2}}{46}$&$\frac{-390258+114939\sqrt{2}-860706\ii-799227\sqrt{2}\,\ii}{920}$\\
(III2$'$)&$-\frac{1}{9}$&$\frac{142\sqrt{7}+82\sqrt{21}}{189}$\\
(III5$'$)&$\frac{-13015-5824\sqrt{5}}{165}$&$\frac{2296320+2775552\sqrt{5}-5491200\sqrt{3}\,\ii-2269696\sqrt{15}\,\ii}{10395}$\\
\bottomrule
\end{tabular}
\end{table}

\section{By-products and remarks}\label{s:remarks}
The rules (R3) and (R4) do not use any information about the weight; they single out, at a point with two legs, the weights for which the series is an algebraic multiple of $1/\pi$. This section records what they give beyond Theorems~\ref{t:A}--\ref{t:D}: new proofs of series of Chan, Wan and Zudilin, six further series at reflected points, a statement of uniqueness, and three remarks on the scope of the method.

\subsection{Series of Chan, Wan and Zudilin}\label{ss:recovered}
The points of fourteen series of \cite[Table~1]{CWZ13} carry two legs (Table~\ref{tab:points}), so these series can be obtained without the theory of Ramanujan-type series for $F^2$ that is used in \cite{CWZ13}.

\begin{proposition}[Recovered series]\label{p:recovered}
The rule (R3), with the legs of Table~\textup{\ref{tab:points}}, gives the series (II1)--(II9), (A1), (A2), (III1), (III3) and (III4) of \cite[Table~1]{CWZ13}: at each of these points the linear weight $d_0n+e_0$ and the constant $C_0$ of \cite{CWZ13} satisfy \eqref{eq:R3c} and its conclusion. The data of the four series at reflected points are in Table~\textup{\ref{tab:recovered}}. Moreover, the two companion series of \cite[Section~7]{CWZ13},
\begin{align*}
\sum_{n=0}^{\infty}\frac{(\frac13)_n(\frac23)_n}{n!^2}\Bigl(P_n'\Bigl(\frac{3\sqrt3}{5}\Bigr)+\sqrt3\,P_n\Bigl(\frac{3\sqrt3}{5}\Bigr)\Bigr)\Bigl(\frac{5}{6\sqrt3}\Bigr)^{n}&=\frac{15}{2\pi},\\
\sum_{n=0}^{\infty}\frac{(\frac12)_n^2}{n!^2}\Bigl(\frac{7}{26\sqrt5}\,P_n'\Bigl(\frac{31}{8\sqrt{15}}\Bigr)+\frac{214}{13\sqrt3}\,P_n\Bigl(\frac{31}{8\sqrt{15}}\Bigr)\Bigr)\Bigl(\frac{\sqrt{15}}{16}\Bigr)^{n}&=\frac{32}{\pi},
\end{align*}
follow from (R3) at the point II1 and from (R1) at the point I4 with the base series (I4), respectively.
\end{proposition}
\begin{proof}
The first statement is verified by the program in the same way as in Section~\ref{ss:proof}. For the companion series recall that $t^nP_n(a/t)=\mean{z^n}$ with $w=a^2-t^2$; hence $\sum_nu_nP_n(v)t^n=H(vt,\,t^2(v^2-1))$, and differentiation with respect to $v$ at fixed $t$ is the operator $(v\,D-t\,L)/(v^2-1)$. A series $\sum_nu_n(\alpha P_n'(v)+\beta P_n(v))t^n$ therefore equals $hH+jDH+lLH$ with $(h,j,l)=(\beta,\ -\alpha v/(1-v^2),\ \alpha t/(1-v^2))$, and the two rules apply to these coordinates; the conditions and the constants are verified by the program.
\end{proof}

\begin{table}[ht]
\centering
\caption{Four series of \cite[Table~1]{CWZ13} at reflected points; here $c=1$ and the type is~II.}\label{tab:recovered}
\smallskip
\footnotesize\setlength{\tabcolsep}{9pt}\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lcccc@{}}
\toprule
label&$d_0n+e_0$&$b$&$m$&$C_0$\\
\midrule
(II8)&$390n-3967$&$39202$&$102^3$&$56355\sqrt{3}$\\
(II9)&$210n-7157$&$287298$&$198^3$&$114345\sqrt{3}$\\
(A1)&$42n+5$&$18$&$18^3$&$\frac{54\sqrt{3}}{5}$\\
(A2)&$66n+7$&$30$&$30^3$&$\frac{50\sqrt{2}}{3}$\\
\bottomrule
\end{tabular}
\end{table}

In particular the nine primed series at the points II2--II7, III1, III3 and III4 can be proved in two ways: by (R3), as in Section~\ref{ss:proof}, or from the base series of \cite{CWZ13} by (R1) or (R2) along one leg. The program checks that both ways give the constants of Tables~\ref{tab:II} and~\ref{tab:III}.

\subsection{Six further series}\label{ss:further}
At the six points II8, II9, A1, A2, III11 and III13 the rule (R3) also admits a weight of the form $(dn+e)\,n/(n+1)$. The resulting series are not in \cite{Sun20}.

\begin{proposition}[Six further series]\label{p:further}
For each row of Table~\textup{\ref{tab:further}} the series \eqref{eq:shape} of the indicated type, with $c=1$, has the sum $C/\pi$. For example,
\begin{equation}\label{eq:A1p}
\begin{aligned}
\sum_{n=0}^{\infty}\frac{462n+487}{18^{3n}}\binom{2n}{n+1}\binom{3n}{n}T_n(18,1)&=\frac{351\sqrt3}{20\pi},\\
\sum_{n=0}^{\infty}\frac{4983n+5081}{30^{3n}}\binom{2n}{n+1}\binom{3n}{n}T_n(30,1)&=\frac{925\sqrt2}{12\pi}.
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
For each row, rule (R3) applies with the legs of Table~\ref{tab:points} and the number $k$ of Table~\ref{tab:k}. As in the proof of Theorems~\ref{t:A}--\ref{t:D} for that rule, the legs exist by Lemmas~\ref{l:explicit} and~\ref{l:modleg}, one has $0<y<1$, and the program verifies the proportionality \eqref{eq:R3c} with the number $k$ and the two statements $k^2\sin^2\pi s=C^2\,y^2(1-y)^2\,M_2^2$ and $k\,C>0$, which say that the value in \eqref{eq:R3c} is $C/\pi$.
\end{proof}

\begin{table}[ht]
\centering
\caption{Six further series with a weight $(dn+e)\,n/(n+1)$; here $c=1$.}\label{tab:further}
\smallskip
\footnotesize\setlength{\tabcolsep}{7pt}\renewcommand{\arraystretch}{1.42}
\begin{tabular}{@{}lccccc@{}}
\toprule
label&type&$\omega(n)$&$b$&$m$&$C$\\
\midrule
(II8$'$)&II&$\frac{(38259n-572659)\,n}{n+1}$&$39202$&$102^3$&$\frac{29361822\sqrt{3}}{5}$\\
(II9$'$)&II&$\frac{(2118858n-103854841)\,n}{n+1}$&$287298$&$198^3$&$\frac{24266841489\sqrt{3}}{20}$\\
(A1$'$)&II&$\frac{(462n+487)\,n}{n+1}$&$18$&$18^3$&$\frac{351\sqrt{3}}{20}$\\
(A2$'$)&II&$\frac{(4983n+5081)\,n}{n+1}$&$30$&$30^3$&$\frac{925\sqrt{2}}{12}$\\
(III11$'$)&III&$\frac{(10671512n-86847877)\,n}{n+1}$&$1684802$&$10416^2$&$\frac{665880558\sqrt{8463}}{65}$\\
(III13$'$)&III&$\frac{(255838792n-7097090237)\,n}{n+1}$&$23990402$&$39216^2$&$\frac{58796347818\sqrt{2451}}{35}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Uniqueness of the weights]\label{r:unique}
At each of the twenty-five points of Table~\ref{tab:points} that are treated by (R3) or (R4), the condition \eqref{eq:R3c} or \eqref{eq:R4c} is one homogeneous linear equation for $(d,e)$, both for the weight $dn+e$ and for the weight $(dn+e)\,n/(n+1)$. Its solution is unique up to a factor. In all fifty cases the ratio $e/d$ turns out to be rational, and the solutions are the weights of Tables~\ref{tab:I}--\ref{tab:D}, \ref{tab:recovered} and~\ref{tab:further} and of \cite[Table~1]{CWZ13}. Thus the linear and the shifted weights at these points to which the rules (R3) and (R4) apply are exactly the known ones together with those of Proposition~\ref{p:further}.
\end{remark}

\begin{remark}[The shape of the quadratic numerators]\label{r:quadratic}
Let $s=\frac12$. The proof of Lemma~\ref{l:weights} shows that $\sum_n(\alpha n+\beta)\,u_nz^n/(2n-1)^2=\beta\,(1-z)F+(\alpha+4\beta)\,z(1-z)F'$ for constants $\alpha$, $\beta$, and the integration by parts in the proof of Lemma~\ref{l:hjl} gives $\mean{z^2F'}=aH-t^2\,LH+2a\,DH-\mean{zF}$. Hence
\[
\sum_{n=0}^{\infty}\frac{\alpha n+\beta}{(2n-1)^2}\,u_n\mean{z^n}=\bigl(\beta-(\alpha+4\beta)\,a\bigr)H+(\alpha+4\beta)\bigl((1-2a)\,DH+t^2\,LH\bigr)+(\alpha+3\beta)\,\mean{zF(z)} .
\]
The last mean is of a different nature. For every function $g$ that is holomorphic in the unit disc, the same integration by parts reads $\mean{z\,(zg)'}=\bigl((w-a^2)L+2a\,D+a\bigr)\mean g$; for $g=4(1-z)F'$ one has $(zg)'=F$ by \eqref{eq:gauss}, so that
\[
\mean{zF(z)}=4\,\bigl((w-a^2)L+2a\,D+a\bigr)\bigl(LH-DH\bigr).
\]
This expression contains second derivatives of $H=F(x)F(y)$, and when it is written by means of the values of $F$ and $F'$ at $x$ and $y$, with the help of \eqref{eq:gauss}, the product $F'(x)F'(y)$ occurs with the coefficient $2w$ (a computation with rational functions, verified by the program). Thus a series with a general quadratic numerator over $(2n-1)^2$ is a linear form in the four products $F(x)F(y)$, $F'(x)F(y)$, $F(x)F'(y)$ and $F'(x)F'(y)$, whereas the rules of Corollary~\ref{c:rules} concern the first three; for $c\ne0$ the fourth product is absent exactly when $\alpha+3\beta=0$, that is, for the numerators $\su\,(2n-1)^2+\sv\,(1-3n)$. This explains the shape \eqref{eq:uv} of the five numerators of Table~\ref{tab:I}.
\end{remark}

\begin{remark}[Where an input is used]\label{r:input}
A second leg, and with it an evaluation without input, is available when $1-y$ or $1-x$ is joined to $x$ by a correspondence that can be made explicit. With the correspondences treated here this is not the case at the points I1--I4 of signature~$2$, for which only correspondences of degree two and three are used, whereas the second correspondence at I3 and I4 has degree five; at the point III2, where $x$ and $y$ are negative; and at the four non-real points II10, II11, II12 and III5. At these nine points the proofs use Theorem~\ref{t:CWZ}.
\end{remark}

\section{Code and reproducibility}\label{s:code}
The computations referred to in the text are collected in a package archived on Zenodo, \doi{10.5281/zenodo.25640132}, together with the programs of the other papers of this series; the folder of the present paper is \texttt{05\_Thirty\_six\_series}. It contains a verification program with three modules, a comparison program, and the programs with which the statements were first verified. The programs require Python~3 with SymPy and mpmath; the comparison program and the programs of the folder \texttt{original} also require python-flint. The verification program ends with the line \texttt{ALL CHECKS PASSED}, and a failed check stops it with the name of the statement.

\smallskip\noindent
\emph{The modules.} The file \texttt{rows.py} contains the data: the series of Tables~\ref{tab:I}--\ref{tab:D}, \ref{tab:bases}, \ref{tab:recovered} and~\ref{tab:further}, the parameters of Table~\ref{tab:params}, and for every point the rule and the legs of Table~\ref{tab:points}. The file \texttt{mqfield.py} implements exact arithmetic in fields $\Q(\sqrt{d_1},\dots,\sqrt{d_r})$, with signs decided by interval arithmetic. The file \texttt{legs.py} contains the seven families, the computation of the modular equations by the first method of Section~\ref{ss:compute}, and the legs \eqref{eq:expleg} and \eqref{eq:modleg}.

\smallskip\noindent
\emph{The program} \texttt{verify\_first36.py} (about ten seconds). Block~1 is numerical: all series of the tables and the two companion series are summed and compared with their constants to thirty digits; the slowest series need about $10^5$ terms. Block~2 verifies symbolically the coefficient identities of Lemma~\ref{l:weights}, the formulas \eqref{eq:Dxy}, and for the seven families the coincidence of the pairs \eqref{eq:PQ}, the formula \eqref{eq:multformula}, the last two columns of Table~\ref{tab:families}, the derivation of $(\Cfour)$ in Remark~\ref{r:sources} and the coefficient $2w$ of Remark~\ref{r:quadratic}. Block~3 computes the eight modular equations and carries out the verification of Section~\ref{ss:proof} for the twenty-three series proved by (R3) and (R4), Block~4 for the thirteen series proved by (R1) and (R2). Block~5 does the same for Theorem~\ref{t:D} and Propositions~\ref{p:recovered} and~\ref{p:further}, including the companion series and the nine alternative proofs, and it solves the fifty linear equations of Remark~\ref{r:unique}. Block~6 is a numerical safeguard with thirty digits: the identity \eqref{eq:HFF} at the points; the two equations \eqref{eq:leg} for every leg; the hypotheses of Lemmas~\ref{l:families} and~\ref{l:complex} for the parameters, together with a walk along the segments used in the proof of Lemma~\ref{l:complex}; and, for the modular legs, the relations $x=\sff(\ii T)$ and $Y_0=\sff(\ii T/N)$ with $T$ given by \eqref{eq:inv}.

\smallskip\noindent
\emph{The program} \texttt{compare\_equations.py} compares the eight modular equations with those computed by the second method of Section~\ref{ss:compute}, which is implemented in \texttt{original/hecke.py}.

\smallskip\noindent
\emph{The folder} \texttt{original}. These are the programs with which the thirty-six series were first verified. They organise the same ideas differently: explicit transformations at the points I1, I2 and I5, the companion series of \cite{CWZ13} at I4 and II1 and a reflection at I3 (\texttt{exact\_checks.py}); a base series of \cite{CWZ13} and one modular equation of degree two, three, five or seven for fourteen series of types II and III, also at the four non-real points (\texttt{modular\_polys.py}, \texttt{modular\_checks.py}); and two modular equations for the remaining ten series (\texttt{hecke.py}, \texttt{sun\_transfer.py}). They are kept as an independent check of the constants. The arguments of Sections~\ref{s:legs}--\ref{s:proofs} replace their justification at the non-real points, avoid the companion series, and reduce the number of series that depend on a base series from twenty-three to thirteen.

\smallskip\noindent
The statements proved by computation are the following: the identities between rational functions in the proofs of Lemmas~\ref{l:weights} and~\ref{l:families}; the eight modular equations; Lemma~\ref{l:explicit}; and, for every series, the hypotheses of the rule, the proportionality of the two vectors and the value of the constant, as described in Section~\ref{ss:proof}. Everything else is proved in the text.

\section{Provenance statement}\label{s:provenance}
The following statement describes the contributions of the two authors, the use of AI systems and the checks that were carried out.

\smallskip\noindent\emph{Contributions.} V.M. found the transfer of periods for the families I--III, with the thirty-six evaluations and their certificates. The audit carried out by S.P.M. reorganised the proof around the notion of a leg, added the lemmas on the complex domains and the explicit parametrisations, and added the eight series of the fourth theorem and the further series of the last section.

\smallskip\noindent\emph{Use of AI systems.} V.M. used ChatGPT and Codex (OpenAI) extensively for mathematical exploration, proof development, numerical verification, programming and revision. S.P.M. used Claude (Anthropic) for the independent audit of the arguments, for working out and writing the detailed proofs of the present version, for the verification programs and for the preparation of the manuscript.

\smallskip\noindent\emph{Verification.} The statements on the legs and the proportionalities of the four rules were verified in exact arithmetic in the number fields of the points by the program \texttt{verify\_first36.py}, written during the audit; the programs of the folder \texttt{original} are those with which V.M. first verified the evaluations. Every series was compared numerically with its closed form. The authors are responsible for the content.


\begin{thebibliography}{99}
\bibitem{Apo90} T. M. Apostol, \emph{Modular functions and Dirichlet series in number theory}, 2nd ed., Graduate Texts in Mathematics \textbf{41}, Springer, New York, 1990. \doi{10.1007/978-1-4612-0999-7}.
\bibitem{Atlas} \emph{Pi Atlas}, an anonymous public collection of series for $1/\pi$ with notes in Chinese, GitHub repository \href{https://github.com/Ceruicis/reciprocal-of-pi-atlas}{\nolinkurl{Ceruicis/reciprocal-of-pi-atlas}}, note \texttt{sun\_primed\_S\_zh.md}; version of commit \texttt{0ac57ff} of 23~December 2026 (the notes were added to the repository between 20 and 23~December 2026).
\bibitem{BBG95} B. C. Berndt, S. Bhargava and F. G. Garvan, \emph{Ramanujan's theories of elliptic functions to alternative bases}, Trans. Amer. Math. Soc. \textbf{347} (1995), no.~11, 4163--4244. \doi{10.1090/S0002-9947-1995-1311903-0}.
\bibitem{BB91} J. M. Borwein and P. B. Borwein, \emph{A cubic counterpart of Jacobi's identity and the AGM}, Trans. Amer. Math. Soc. \textbf{323} (1991), no.~2, 691--701. \doi{10.1090/S0002-9947-1991-1010408-0}.
\bibitem{Bra51} F. Brafman, \emph{Generating functions of Jacobi and related polynomials}, Proc. Amer. Math. Soc. \textbf{2} (1951), no.~6, 942--949. \doi{10.1090/S0002-9939-1951-0045875-2}.
\bibitem{CWZ13} H. H. Chan, J. Wan and W. Zudilin, \emph{Legendre polynomials and Ramanujan-type series for $1/\pi$}, Israel J. Math. \textbf{194} (2013), no.~1, 183--207. \doi{10.1007/s11856-012-0081-5}. Equation numbers refer to the preprint MPIM~2011-36.
\bibitem{DLMF} \emph{NIST Digital Library of Mathematical Functions}, F. W. J. Olver, A. B. Olde Daalhuis, D. W. Lozier, B. I. Schneider, R. F. Boisvert, C. W. Clark, B. R. Miller, B. V. Saunders, H. S. Cohl and M. A. McClain, eds., \href{https://dlmf.nist.gov/}{\nolinkurl{dlmf.nist.gov}}.
\bibitem{Sun14} Z.-W. Sun, \emph{On sums related to central binomial and trinomial coefficients}, in: Combinatorial and Additive Number Theory---CANT 2011 and 2012, Springer Proc. Math. Stat. \textbf{101}, Springer, New York, 2014, pp.~257--312. \doi{10.1007/978-1-4939-1601-6_18}.
\bibitem{SunList} Z.-W. Sun, \emph{List of conjectural series for powers of $\pi$ and other constants}, preprint, \arxiv{1102.5649v47}, 2014.
\bibitem{Sun20} Z.-W. Sun, \emph{New series for powers of $\pi$ and related congruences}, Electron. Res. Arch. \textbf{28} (2020), no.~3, 1273--1342. \doi{10.3934/era.2020070}. Numbers of conjectures and remarks refer to \arxiv{1911.05456v10}.
\bibitem{Wan14} J. G. Wan, \emph{Series for $1/\pi$ using Legendre's relation}, Integral Transforms Spec. Funct. \textbf{25} (2014), no.~1, 1--14. \doi{10.1080/10652469.2013.809072}.
\bibitem{WZ12} J. Wan and W. Zudilin, \emph{Generating functions of Legendre polynomials: a tribute to Fred Brafman}, J. Approx. Theory \textbf{164} (2012), no.~4, 488--503. \doi{10.1016/j.jat.2011.12.001}.
\bibitem{WY22} L. Wang and Y. Yang, \emph{Ramanujan-type $1/\pi$-series from bimodular forms}, Ramanujan J. \textbf{59} (2022), no.~3, 831--882. \doi{10.1007/s11139-021-00532-6}.
\end{thebibliography}
\end{document}